\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{newtxtext}
\usepackage{mathtools,amsthm}
\usepackage{newtxmath}

\usepackage{microtype,booktabs,array,multirow,catchfile,float}
\usepackage{enumitem,xcolor,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{titlesec}
\usepackage{xurl}
\definecolor{ink}{HTML}{162E46}
\definecolor{sea}{HTML}{00695E}
\definecolor{muted}{HTML}{45596D}
\definecolor{pale}{HTML}{E8F4F1}
\definecolor{papergray}{HTML}{F0F3F6}
\definecolor{clay}{HTML}{9F491B}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdftitle={Table contacts in the maximum overhang problem},
 pdfsubject={Exact values through 19 blocks and a single-base comparison through 44},
 pdfauthor={Yi Ni},pdfkeywords={block stacking, static equilibrium, overhang, computer-assisted proof}]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\newcommand{\draftdate}{3 January 2027}
\fancypagestyle{first}{\fancyhf{}
 \fancyfoot[L]{\footnotesize\sffamily\color{muted}License: HEX 1.0}
 \fancyfoot[R]{\small\sffamily\color{ink}\thepage}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.6em}{}
\titleformat{\subsubsection}{\normalsize\bfseries\color{ink}}{\thesubsubsection}{.5em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .7ex minus .2ex}{1.0ex}
\titlespacing*{\subsection}{0pt}{1.65ex plus .5ex minus .2ex}{.7ex}
\titlespacing*{\subsubsection}{0pt}{1.4ex plus .3ex}{.4ex}
\newtheoremstyle{claim}{.8em}{.65em}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{claim}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}

\setlist{leftmargin=1.7em,topsep=.3em,itemsep=.15em,parsep=.1em}
\renewcommand{\arraystretch}{1.14}

\allowdisplaybreaks[1]
\newcommand{\half}{\tfrac12}
\newcommand{\pos}[1]{\left(#1\right)_{+}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Root}{D_1}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\parhead}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\pr}[1]{\href{https://github.com/lefttosolve2/open-math-agents/pull/#1}{\##1}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\dd}{\mathrm d}

\newcommand{\tdash}{\textemdash}
\begin{document}
\thispagestyle{first}
\noindent{\small\sffamily\bfseries\color{sea}MATHEMATICS
\hfill \draftdate}\par
\vspace{.9em}
{\fontsize{19.8}{23}\selectfont\bfseries\color{ink}\noindent Table contacts in the maximum overhang problem\par}
\vspace{.23em}
{\large\color{muted}\noindent Exact values through 19 blocks and a single-base comparison through 44\par}
\vspace{.55em}
{\noindent Yi Ni\quad\textbullet\quad\href{mailto:yini@andrew.cmu.edu}{yini@andrew.cmu.edu}\quad\textbullet\quad ORCID \href{https://orcid.org/0009-0005-1664-6011}{0009-0005-1664-6011}\par}
\vspace{.55em}
{\color{sea}\hrule height .8pt}
\vspace{.75em}
\noindent\textbf{Abstract.}
Can several blocks on a table support a greater overhang than a single block?
For horizontal unit blocks in planar equilibrium we prove that one base
suffices for every size $N\le44$. The comparison through 31 also follows by
combining statements in a public proof tree, and a public note reports an
unpublished formal proof through 35. With exactly $B$ bases we show that the optimum equals
the single-base optimum for $K=N-B+1$ blocks whenever $K\le19$, and
determine this value exactly. For $3\le K\le19$, every stack within
$1/25000$ of this optimum is spinal: the block reaching farthest right is
unique, and its full set of geometric supports forms a single chain.
The upper bounds permit branching, endpoint contacts and idle bases.
We give direct proofs through seven effective blocks. Larger cases use
integer certificates for bounds at two vertical cuts, so the proof is
computer-assisted. For stacks of any size we also show that $m$ blocks added
below a single-base stack of $n$ blocks can increase its reach by a constant times
$m^{4/3}/(n+m)$, and that the overhang is at most polylogarithmic in $N$
when the number of blocks in each layer is bounded. All theorems have been
verified in Lean~4. The comparison for arbitrary $N$ remains open.

\section{Results and context}\label{sec:intro}
A single column of $N$ unit blocks can reach half the $N$th harmonic number
past the edge of a table. More general stacks can reach distances of order
$N^{1/3}$ \cite{PZ,PPTWZ}, and Paterson and Zwick
\cite[pp.~3--4]{PZ} reported numerical optima through 30 blocks. The freedom to place several blocks in a layer
is crucial. How much freedom does one need in the \emph{bottom} layer?
Zha, Zhuang and Chang \cite[\S7, Problem 2]{ZZC} ask whether more than one
block on the table can ever improve the optimum at fixed $N$.

Throughout, we work in the zero-margin model of Section~\ref{sec:model}.
The table ends at $x=0$, and all blocks have unit length and unit weight.
A block in layer 1 is called a \emph{base}. Write $d$ for the largest right endpoint in a stack and
\[
 D_B(N)=\sup_{\#\text{bases}=B} d,\qquad
 D(N)=\max_{1\le B\le N}D_B(N),\qquad K=N-B+1.
\]
The supremum is over balanced stacks of exactly $N$ blocks. In particular,
$\Root(N)$ has exactly one base and imposes no additional condition on the
higher layers. The number of blocks above the bases is $K-1$.

\begin{theorem}[Fixed number of bases]\label{thm:fixed}
For all integers $1\le B\le N$ with $K\le19$,
\[
                   D_B(N)=\Root(K)=A_K .
\]
The algebraic numbers $A_K$ are defined below. Consequently $D(N)=A_N$
for $N\le19$, and the optimum with at least two bases is $A_{N-1}$ for
$2\le N\le20$.
\end{theorem}

\begin{theorem}[One base suffices through 44 blocks]\label{thm:equality}
For $1\le N\le44$ one has $D(N)=\Root(N)$. More generally, for every
$1\le B\le N$ with $K\le43$,
\[
                  \Root(K)\le D_B(N)<\Root(K+1).
\]
\end{theorem}

For $20\le N\le44$ the second theorem leaves the exact value of
$\Root(N)$ undetermined. The proofs of both theorems are
computer-assisted, although the cases through seven effective blocks are
treated by hand in Section~\ref{sec:small}. All theorems and corollaries
of this paper also have formal proofs in Lean, see Section~\ref{sec:lean}.
Theorem~\ref{thm:stability} controls the geometry near $A_K$.
Section~\ref{sec:growth} contains two bounds for stacks of any size. By
Theorem~\ref{thm:gain}, a least counterexample to $D(N)=\Root(N)$ would have
$O(N^{3/4})$ bases. By Theorem~\ref{thm:narrow}, a stack with at most $r$
blocks per layer has overhang $O_r((\ln N)^r)$.

\subsection{The exact values}
Put $A_1=1/2$, $A_2=3/4$, $A_3=1$ and $A_5=(12-\sqrt{30})/5$.
For the other indices use the following heights.
\begin{center}
\begin{tabular}{c@{\hspace{2em}}cccccc}
\toprule
$K$ & $4$ & $6,7$ & $8$--$10$ & $11$--$14$ & $15$--$18$ & $19$\\
$h$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\
\bottomrule
\end{tabular}
\end{center}
Choose the unique $b>0$ for which
\begin{equation}\label{eq:loads}
  t_0=0,\qquad t_1=b,\qquad
  t_{j+1}=\frac{t_j^2}{t_{j-1}+1/2}\quad(1\le j<h),\qquad t_h=K.
\end{equation}
Define
\begin{equation}\label{eq:Ah}
  P_h(K)=h-\sum_{j=1}^h\frac{t_{j-1}+1/2}{t_j},
  \qquad A_K=P_h(K) \quad\text{at the indicated height}.
\end{equation}
The parameter $h$ counts levels up to the block that attains the bound.
There can be blocks above it. For example $A_6=1.436700214371368\ldots$,
with $4b^4-6b-3=0$. Among six-block stacks with two or more bases the
optimum drops to $A_5=1.304554884989\ldots$.

\subsection{What needs proving}
The recurrence \eqref{eq:loads} is the loaded-spine recurrence of Paterson
and Zwick \cite[\S3]{PZ}. The values in the displayed range agree with the
spinal optima in \cite[Theorem~29 and Appendix~C]{ZZC}. Their Theorem~30
reports single-root bounds for 5 through 16 that depend on numerical solver
closures. Our fixed-count theorem gives a solver-independent upper
bound for this range. At $N=17,18,19$, setting $B=1$ also shows that
the single-base optimum equals the spinal optimum. In particular
this settles the $N=17$ comparison posed in \cite[\S7, Problem~3]{ZZC}.
The formula $D_B(N)=\Root(N-B+1)$ for all $N$ and $B$ was conjectured in a
public note \cite{fixednote}, which gives numerical evidence for $B=2,3$ and
observes that it would imply $D(N)=\Root(N)$. Theorem~\ref{thm:fixed}
proves it for $K\le19$.
Jung
\cite{J5,J5U} separately treats the single-base and unrestricted five-block
problems. The common multi-base bound $5/4$ in \cite[Theorem~1]{J5U}
suffices for equality at five. Theorem~\ref{thm:fixed} gives the sharp
multi-base value $A_4=(15-4\sqrt2)/8$, known for the profile $(2,2,1)$
\cite[Proposition~6]{J5U}. The four-block value goes back to Ainley
\cite{Ainley,PZ}. Jung's results at 20 through 60 concern the spinal class
\cite{J31,J60}. At 20 and 30, \cite{J31} also gives non-spinal
single-base witnesses exceeding the corresponding spinal optima.

A public proof tree \cite{LTS}--\cite{rowlower} already
implies the base comparison through 31. To see the implication, induct on
$N$ using the stronger assertion that each given stack has a single-base
match. Claim H1 of \cite{R1}, addressed in \cite{R1small}, gives either
a match or $N\ge12$, a target layer at least six, and at least two blocks
in each of the first three layers. For $12\le N\le31$, H1 of \cite{rows}
as treated in \cite{rowupper} then bounds the target by a listed value
plus a half-harmonic increment. Its other alternative requires $N\ge70$.
Claim H2, treated in \cite{rowlower}, realizes the comparison values. The
remaining all-size claim of the proof tree is not needed for these sizes.
For $N=32$, however, the same argument leaves open targets in layer 10 or
higher. In a note of 26 December 2026 the author of \cite{rows} reports
that the comparison through 35 has been verified in Lean \cite{note35}. We
found no public copy of that proof, and no earlier claim for
$36\le N\le44$. Our upper-bound argument does not rely on these results and is
self-contained, while some of our lower bounds use integer witnesses from
two of these files, which we recheck from the equilibrium equations.

Hohm et al.\ \cite{Hohm} impose a single base in their evolutionary
search, and the search in \cite{numeric} requires each base to carry an
upper load, whereas we allow idle bases. The Physics Commons task \cite{PC}
allows any number of bases but requires positive overlap between
supporting blocks. Its targets at 100 and 1,000 blocks are constructive
lower bounds. The two corresponding examples in \cite{Numaro}, which also
proposes an asymptotic lower bound, each use one base.

A recent preprint \cite[Theorem~1]{Myles} allows any number of table
blocks and point contacts. It states the upper bound
$d+3/2\le 2.31N^{1/3}$ and leaves the effect of extra bases open.
Other work treats base separation \cite{R3} and the martingales carried by
the forces in finite and infinite stacks \cite{Ercan}.

The argument below separates two uses of the rightmost load in each layer.
If it never increases on the way to a target, a strictly convex minimization
gives \eqref{eq:Ah}. A load increase forces part of a block to be supported
farther left. We quantify the loss with a cut inequality and exclude all
such paths through effective size 19. For larger sizes we compare the
multi-base upper bounds directly with feasible stacks. The two-cut method
builds on \cite{rows,rowupper,R1small}. Allowing variable distances between
the cuts and keeping signed moments of the same group together gives
stronger estimates. At size 44 we also exploit the exact total weight in
the first few layers of width two.

\section{The model and two elementary bounds}\label{sec:model}
Block $i$ has center coordinate $x_i$, integer layer $\lambda_i\in\{1,\dots,N\}$
and interval $I_i=[l_i,r_i]=[x_i-\half,x_i+\half]$. Interiors in the same
layer are disjoint. Layers are numbered from the table upwards and their
blocks from left to right. The table, labelled 0, occupies $(-\infty,0]$
in layer 0. Only vertical, nonnegative contact forces are allowed.
For $j$ immediately below $i$, write $F_{ij}\ge0$ for the upward force on
$i$ and $M_{ij}$ for its moment about zero. The downward reaction on $j$
is applied at the same point. Multiple forces between one pair can be
replaced by their resultant because the contact interval is convex.

For blocks in adjacent layers impose
\begin{equation}\label{eq:incidence}
 F_{ij}l_i\le M_{ij}\le F_{ij}r_i,\qquad
 F_{ij}l_j\le M_{ij}\le F_{ij}r_j.
\end{equation}
For the table replace the second pair by $M_{i0}\le0$. All other pairs
have zero force and moment. Thus $F_{ij}=0$ forces $M_{ij}=0$, while for
$F_{ij}>0$ the point $p_{ij}=M_{ij}/F_{ij}$ belongs to the intersection.
Degenerate intersections are allowed. The conditions are bilinear when
both force and position are unknown. Equilibrium of block $i$ means
\begin{equation}\label{eq:balance}
 \sum_j F_{ij}=1+\sum_k F_{ki}=:w_i,\qquad
 \sum_j M_{ij}=x_i+\sum_k M_{ki}=:w_i q_i .
\end{equation}
We call $w_i$ the load including self-weight and $q_i$ the pressure center.
The unit weight at the center implies
\begin{equation}\label{eq:interior}
 w_i(q_i-l_i)\ge\half,\qquad w_i(r_i-q_i)\ge\half .
\end{equation}
In particular $q_i$ lies in the interior, and pressures are strictly ordered
along each layer. Every block needs positive support, so occupied layers are
consecutive from 1. Summing \eqref{eq:balance} over a layer and all higher
layers shows that the sum of loads in the layer is exactly the number of
blocks at or above it. The sum of load moments there is the sum of their
center coordinates. For a base, $q_i\le0$.

\parhead{Four different restrictions}
A general stack permits any number of bases. In a single-base stack only
layer 1 is restricted. A unique-support chain is a specified descending path
with one support per step in the chosen contact representation
\cite[Proposition~21(ii)]{ZZC}. Such a representation may omit unused
geometric contacts and may include contacts carrying zero force.
For a \emph{spinal} stack, start from the
lowest block reaching $d$ and take its recursive set of all geometric
supports. That set has one block in each layer it meets. Other blocks can
act as counterweights. Following \cite[\S4.2]{ZZC} we count closed
intersections in this geometric definition, even at zero force. The original
resting relation of \cite[\S2]{PZ} requires strict overlap. None of the upper
bounds uses a bound on the number of contacts. A column with one block per
occupied layer is more restrictive still.

\begin{lemma}[Attainment and extension]\label{lem:extend}
The extrema $D_B(N)$ are attained. For $1\le n\le N$,
\begin{equation}\label{eq:growth}
 \Root(N)\ \ge\ \Root(n)+\frac12\sum_{j=n+1}^{N}\frac1j .
\end{equation}
Also $D_B(N)\ge\Root(K)$.
\end{lemma}
\begin{proof}
We give the gap-closing argument from \cite{price}. Each connected component
of the union of all projected intervals contains a base, by following a
positive-support path. Its left endpoint is strictly negative by
\eqref{eq:interior}. If the rightmost component ends left of zero, translate
it until it ends at zero. Close each remaining gap from right to left by
translating the next component until the endpoints meet. Each moved
component ends at or to the left of zero, hence its table contacts remain
allowed. Translate its moments with its forces. There are no positive
forces across a gap. New endpoint contacts can be given force zero.
Neither the layer counts nor the base count change and $d$ does not decrease.

The projected span is now at most $N$ and contains zero. Hence it suffices
to consider intervals in $[-N,N]$. Each load is at most $N$, and each moment
has absolute value at most $N^2$. The closed constraints above for the
finitely many layer choices give a compact set. It is nonempty, for instance
by using a column and $B-1$ isolated bases.

The extension is also part of claim H3 of \cite{R1}. Translate an $n$-block single-base stack rightward until
its table force acts at zero. Raise the stack by one layer and move it
right by $\delta=1/[2(n+1)]$. Insert a new base $[\delta-1,\delta]$.
It supplies force $n$ at $\delta$ to the old base and receives its own
table reaction at zero since $n\delta+\delta-\half=0$. Iteration proves
\eqref{eq:growth}. Adding $B-1$ isolated bases far to the left of a
$K$-block rooted stack proves the last assertion.
\end{proof}

\begin{lemma}[Rightmost pressures]\label{lem:right}
Let $u_k,y_k,R_k$ be $w_i,q_i,r_i$ for the rightmost block of layer $k$.
If $u=u_k$ and $v=u_{k+1}$, then
\begin{equation}\label{eq:right}
 R_k\le y_k+1-\frac1{2u},\qquad
 y_{k+1}\le y_k+1-\frac{\min(u,v)+1/2}{u}.
\end{equation}
At the bottom,
\begin{equation}\label{eq:bottom}
 R_1\le1-\frac1{2K},\qquad
 y_2\le1-\frac{u_2+1/2}{K}
\end{equation}
whenever the indicated layers exist.
\end{lemma}
\begin{proof}
The first inequality is \eqref{eq:interior}. Write $l=R_k-1$.
Every other block of layer $k$ ends at or before $l$. Taking moments
about $l$ for the next rightmost block, only its forces on the rightmost
lower block can give positive contributions. Those contributions are
bounded by the entire upper-load moment on that lower block. Hence
\[
 v(y_{k+1}-l)\le u(y_k-l)-\half,\qquad y_{k+1}\le l+1 .
\]
If $v\le u$, add $(u-v)(y_{k+1}-l)\le u-v$. For $v>u$, the conclusion
follows by decreasing $v$ to $u$ on the left when $y_{k+1}\ge l$, and by
\eqref{eq:interior} otherwise. Finally $y_1\le0$, $u_1\le K$ and
$u_2\le K-1$. If $u_2>u_1$, the second bound in \eqref{eq:right}
already makes $y_2$ negative. This proves \eqref{eq:bottom}.
\end{proof}

This comparison, also used in \cite{R1,price}, never assumes a force
between the two marked blocks. We will often replace a singleton layer
by a table at its pressure $y_k$. The blocks at and above it form a
single-base stack on that table. In particular, if layer 2 is a singleton,
$u_2=K-1$ and its entire upper assembly reaches at most
$\Root(K-1)+1/(2K)$ by \eqref{eq:bottom}. This also follows by the
single-layer reduction of \cite[Theorem~6]{ZZC} in the one-base case.

\section{A direct check through seven effective blocks}\label{sec:small}
\subsection{Six blocks with one base}
The following rational stack reaches $43/30>7/5$. Letter labels refer to
Figure~\ref{fig:six}. From bottom to top the center coordinates are
\[
 \mathrm B:-1/12,\quad
 (\mathrm L,\mathrm A):(-19/24,1/3),\quad
 (\mathrm C,\mathrm T):(-1/2,14/15),\quad
 \mathrm H:13/120.
\]
The two separations within layers are $9/8$ and $43/30$. Here and below
a label $ij$ denotes support of $i$ by $j$. Omitted forces and moments
vanish.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.3cm,y=.96cm,block/.style={draw=ink,line width=.5pt},
 point/.style={fill=clay,draw=white,line width=.28pt},font=\normalsize]
  \fill[papergray] (-1.49,-.48) rectangle (0,0);
  \draw[ink,thick] (-1.49,0)--(0,0)--(0,-.48);
  \draw[densely dashed,muted] (0,-.5)--(0,4.33);
  \draw[block,fill=pale] ({-7/12},0) rectangle ({5/12},1);
  \draw[block,fill=papergray] ({-31/24},1) rectangle ({-7/24},2);
  \draw[block,fill=pale] ({-1/6},1) rectangle ({5/6},2);
  \draw[block,fill=papergray] (-1,2) rectangle (0,3);
  \draw[block,fill=pale] ({13/30},2) rectangle ({43/30},3);
  \draw[block,fill=papergray] ({-47/120},3) rectangle ({73/120},4);
  \node at ({-1/12},.5) {$\mathrm B$};
  \node at ({-19/24},1.5) {$\mathrm L$};
  \node at ({1/3},1.5) {$\mathrm A$};
  \node at (-.5,2.5) {$\mathrm C$};
  \node at ({14/15},2.5) {$\mathrm T$};
  \node at ({13/120},3.5) {$\mathrm H$};
  \foreach \X/\Y in {0/0,{-7/12}/1,{5/12}/1,{-3/8}/2,{-1/6}/2,{5/6}/2,0/3,{13/30}/3}
   \draw[point] (\X,\Y) circle[radius=2.15pt];
  \draw[muted,densely dashed] ({43/30},2)--({43/30},-.47);
  \draw[{Stealth[length=4pt]}-{Stealth[length=4pt]},sea]
    (.01,-.34)--node[fill=white,inner sep=1pt]{$43/30$}({43/30-.01},-.34);
  \node[below left,muted] at (-.04,.02) {\scriptsize $0$};
\end{tikzpicture}
\caption{A six-block witness. Dots mark the eight positive contacts.
Blocks B, A and T form the geometric support chain of the rightmost block T.
Vertical scale is arbitrary.}
\label{fig:six}
\end{figure}

\begin{center}
\small
\begin{tabular}{@{}crrrl@{}}
\toprule
$ij$ & $F_{ij}$ & $p_{ij}$ & $M_{ij}$ & Contact interval\\
\midrule
$\mathrm B0$ & $6$ & $0$ & $0$ & $[-7/12,0]$\\
$\mathrm{LB}$ & $2$ & $-7/12$ & $-7/6$ & $[-7/12,-7/24]$\\
$\mathrm{AB}$ & $3$ & $5/12$ & $5/4$ & $[-1/6,5/12]$\\
$\mathrm{CL}$ & $1$ & $-3/8$ & $-3/8$ & $[-1,-7/24]$\\
$\mathrm{CA}$ & $3/4$ & $-1/6$ & $-1/8$ & $[-1/6,0]$\\
$\mathrm{TA}$ & $5/4$ & $5/6$ & $25/24$ & $[13/30,5/6]$\\
$\mathrm{HC}$ & $3/4$ & $0$ & $0$ & $[-47/120,0]$\\
$\mathrm{HT}$ & $1/4$ & $13/30$ & $13/120$ & $[13/30,73/120]$\\
\bottomrule
\end{tabular}
\qquad
\begin{tabular}{@{}cll@{}}
\toprule
 & Force balance & Moment balance\\
\midrule
$\mathrm H$ & $3/4+1/4=1$ & $0+13/120=13/120$\\
$\mathrm T$ & $5/4=1+1/4$ & $25/24=14/15+13/120$\\
$\mathrm C$ & $1+3/4=1+3/4$ & $-3/8-1/8=-1/2+0$\\
$\mathrm A$ & $3=1+5/4+3/4$ & $5/4=1/3+25/24-1/8$\\
$\mathrm L$ & $2=1+1$ & $-7/6=-19/24-3/8$\\
$\mathrm B$ & $6=1+2+3$ & $0=-1/12-7/6+5/4$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{All six-block profiles with at least two bases}
Put $V=(12-\sqrt{30})/5$, so $13/10<V<4/3$. We prove $d\le V$
whenever $K\le5$. The following table lists every multi-base composition
of six. The first gap between successive units cannot be a cut, and the
remaining four gaps are free. For general $K\le5$, the possible sequences
above the bases are exactly the same. We bound each occupied layer, using
the rightmost block in that layer.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Occupancies from bottom to top & Further estimate after layers 1 and 2\\
\midrule
$(6)$, $(5,1)$, $(4,2)$, $(3,3)$, $(2,4)$ & None needed\\
$(4,1,1)$, $(3,2,1)$, $(2,3,1)$, $(2,2,2)$ & Layer 3 with $v=1$\\
$(3,1,2)$, $(2,1,3)$ & Layer 3 with $v=1$\\
$(3,1,1,1)$, $(2,1,1,2)$, $(2,2,1,1)$ & Singleton layer 3\\
$(2,1,2,1)$ & Two blocks in layer 3\\
$(2,1,1,1,1)$ & Column above the bases\\
\bottomrule
\end{tabular}
\end{center}

\parhead{Layers 1 and 2}
The bases end before 1 by \eqref{eq:bottom}. Put $u=u_2$ and $v=u_3$
when defined. By \eqref{eq:right} and \eqref{eq:bottom},
\[
 R_2\le\frac{19}{10}-\frac u5-\frac1{2u}
 \le\frac{19}{10}-\sqrt{\frac25}<\frac{13}{10}.
\]

\parhead{Layer 3}
If $v>u$, then $R_3\le y_2-1/(2u)+1$, already bounded above. Otherwise
\begin{equation}\label{eq:small3}
 R_3\le\frac{29}{10}-\frac u5-\frac{v+1/2}u-\frac1{2v}.
\end{equation}
For $v=1$ this is at most $12/5-2\sqrt{3/10}=V$ by the arithmetic--geometric
mean inequality. If $v>1$ and layer 2 is a singleton, then either $u=4$
or $(u,v)=(3,2)$. The respective bounds are
\[
 \frac{79}{40}-\frac v4-\frac1{2v}\le\frac{79}{40}-\frac1{\sqrt2}
       <\frac{13}{10},\qquad
 \frac{73}{60}<\frac{13}{10}.
\]
If $v>1$ and layer 2 has at least two blocks, the four available upper
blocks force counts $(2,1,1)$ above the bases. Thus $v=2$ and
\eqref{eq:small3} is at most $53/20-\sqrt2<5/4$.

\parhead{Layers 4 and 5}
A singleton third layer with $v=2$ supports just one more block.
Both layers have the same upper bound $y_3+3/4$ already used for layer 3.
For layer counts $(1,1,2)$ above the bases, successive use of
\eqref{eq:right} gives $R_4\le1/10+1/8+1/2+1/2=49/40$.
For counts $(1,2,1)$, $u=4$, $1\le v\le2$, and
\[
 R_4\le\frac{99}{40}-\frac v4-\frac3{2v}\le\frac{49}{40}
\]
by monotonicity on the stated interval. For four singleton layers above
the bases the bound through layer 5 is
$1/10+1/8+1/6+1/4+1/2=137/120$. This exhausts the table. Hence
\[
 \max_{B\ge2} D_B(6)\le V<43/30\le\Root(6).
\]
In particular the desired six-block equality already follows.

\subsection{Sharpness through effective size five}
The first three optima are immediate. For $K=1$ the blocks are bases only.
For $K=2$ use \eqref{eq:bottom} and one extension. For $K=3$ a column
above the bases reaches at most $11/12$. With two blocks in layer 2 the
bound is 1, attained by a base centered at zero and two unloaded blocks
centered at its endpoints.

For $K=4$, the second-layer bound is
$15/8-u/4-1/(2u)\le A_4$. If $v>u$ the third-layer bound is no larger.
If $v=1$, \eqref{eq:right} gives $19/8-u/4-3/(2u)\le19/8-\sqrt{3/2}<A_4$.
If $1<v\le u$, all three upper layers are singletons and the bound is
$1/8+1/6+1/4+1/2=25/24$. These cases include the only possible fourth
layer.

Here are attaining stacks for both $K=4,5$. Write $i=K-4$,
$u=\sqrt{K(i+1/2)}$, and
\[
 r=1-\frac{u+1/2}{K},\qquad s=r+1-\frac{i+1/2}{u},\qquad
 z=r-1+\frac1{2(K-1-u)}.
\]
Use a base $\mathrm B$ ending at $r$, then $\mathrm L,\mathrm A$ ending at
$z,s$. The next layer has $\mathrm C$ centered at
$c=(K-2-u)z+(u-1-i)(s-1)$, and for $i=1$ also $\mathrm T$ centered at $s$.
The complete support data are
\[
\begin{array}{c|cccccc}
 ij &\mathrm B0&\mathrm{LB}&\mathrm{AB}&\mathrm{CL}&\mathrm{CA}&\mathrm{TA}\\ \hline
 F&K&K-1-u&u&K-2-u&u-1-i&i\\
 p&0&r-1&r&z&s-1&s
\end{array}
\]
with the last column omitted for $i=0$. In the two cases $7/5<u<3/2$
and $27/10<u<11/4$, respectively. These intervals give
$0<s-1-z<1/2$ and $z-1<r-1<z<s-1<r<s$. Thus $\mathrm C$ covers both
of its contact points and is separated from $\mathrm T$ if present.
The force sums follow from $K=4+i$. The moment equations reduce to
the definitions of $c$, $s$, $z$ and $r$. The reach is $s+i/2=A_K$.
An idle extra base yields equality at $V$ in the six-block multi-base
problem. Extra idle bases give the lower bound for any prescribed $B$.

\subsection{A height bound and exact constructions for six and seven}
\begin{lemma}[Nonincreasing loads]\label{lem:stationary}
For any target layer $s\le K$, if
$K\ge u_2\ge\cdots\ge u_s$, then $R_s\le P_s(K)$.
\end{lemma}
\begin{proof}
For this estimate replace $u_1$ by $K$ and put $u_{s+1}=0$.
Equations \eqref{eq:bottom} and \eqref{eq:right} telescope to
\begin{equation}\label{eq:stationary}
 R_s\le s-\sum_{k=1}^s\frac{u_{k+1}+1/2}{u_k}.
\end{equation}
Relax $u_2,\dots,u_s$ to arbitrary positive reals. In the logarithms
of these variables the subtracted sum is strictly convex. It is a sum
of positive multiples of exponentials of affine functions, including
$1/(2u_k)$ for every variable. Its stationary equations are
$u_k^2=u_{k-1}(u_{k+1}+1/2)$ for $2\le k\le s$. Read in reverse order,
they give \eqref{eq:loads}.

For existence and uniqueness let $e_j=\dd\log t_j/\dd\log b$. Then
$e_1=1$, $e_2=2$ and
\[
 e_{j+1}=2e_j-e_{j-1}\frac{t_{j-1}}{t_{j-1}+1/2}>e_j
 \quad(j\ge2)
\]
by induction. Each $t_j$ for $j\ge1$ tends to zero as $b\downarrow0$ and
to infinity as $b\to\infty$, the latter by $e_j\ge1$. Thus the stationary
point exists and is the global minimum. For $s=1$ use
$P_1(K)=1-1/(2K)$ directly.
\end{proof}

For $K=6,7$ put $a=2b^2$, where $4b^4=K(b+1/2)$. Thus
\[
 A_K=P_3(K)=3-\frac{a+1/2}K-\frac{b+1/2}a-\frac1{2b}.
\]
We give one construction for both sizes. Use the labels from
Figure~\ref{fig:six} and add a block $\mathrm J$ over $\mathrm H$ only for
$K=7$. The right endpoints of $\mathrm B,\mathrm L,\mathrm A,\mathrm C,
\mathrm T$ are $r,z,s,c,t$. Set
\[
 r=1-\frac{a+1/2}{K},\quad
 s=r+1-\frac{b+1/2}{a},\quad
 t=s+1-\frac1{2b},\quad
 z=r-1+\frac1{2(K-1-a)},
\]
\[
 c=\frac{1/2+(K-2-a)z+(a-1-b)(s-1)}{K-3-b},\qquad
 x=\frac{(K-4-b)c+(b-1)(t-1)}{K-5}.
\]
Both $\mathrm H$ and $\mathrm J$, when present, have center $x$. Use
the forces below, omitting the last column at six.
{\small\[
\begin{array}{c|ccccccccc}
ij & \mathrm B0&\mathrm{LB}&\mathrm{AB}&\mathrm{CL}&\mathrm{CA}&\mathrm{TA}
 &\mathrm{HC}&\mathrm{HT}&\mathrm{JH}\\ \hline
F&K&K-1-a&a&K-2-a&a-1-b&b&K-4-b&b-1&K-6\\
p&0&r-1&r&z&s-1&s&c&t-1&x
\end{array}
\]}
The sums give force balance. The six moment equations from
$\mathrm B,\mathrm L,\mathrm A,\mathrm C,\mathrm T,\mathrm H$ are precisely
the definitions of $r,z,s,c,t,x$, respectively. A vertical extra block is
balanced at its center. Here is a short rational interval check. A listed
integer $j$ for a variable $z'$ gives the open interval
$j<10^d z'<j+1$, with $d=7$ for $b$ and $d=5$ otherwise.
\begin{center}\small
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$K$ & $b$ & $r$ & $z$ & $s$ & $c$ & $t$ & $x$\\ \midrule
6 & 12779099 & 37231 & $-33932$ & 82796 & 4702 & 143670 & 15531\\
7 & 13394688 & 41594 & $-37673$ & 90332 & $-5734$ & 153004 & 4236\\
\bottomrule
\end{tabular}
\end{center}
Check $b$ by the signs of the quartic at the two endpoints. Substitute
that interval directly into the formulas, keeping rational bounds at all
intermediate steps. They imply positivity of all required forces and
\[
 z-1<r-1<z<s-1<r<s,\quad
 c-1<z<s-1<c<t-1<s<t,\quad
 x-\half<c<t-1<x+\half<t .
\]
These are the contact and separation checks. The largest right endpoint
is $t=A_K$.

\subsection{The upper bound for six effective blocks}
The first two layers have bound $23/12-1/\sqrt3<17/12$ from
\eqref{eq:bottom} and \eqref{eq:right}. This bound also suffices for
layer 3 if $v>u$. Otherwise Lemma~\ref{lem:stationary} applies.
As $A_6>17/12$, only targets in layer 4 or above require attention.

If layer 2 is a singleton, its upper assembly reaches at most
$1/12+V<17/12$. If layer 2 has at least two blocks and layer 3 is a
singleton, then $v=2$ or $3$. The upper bound $y_3+A_v$ is at most
$y_2-1/(2u)+1$ when $v>u$. Otherwise
\[
 y_3\le \frac{23}{12}-2\sqrt{(v+1/2)/6}
\]
by the arithmetic--geometric mean inequality. Adding $A_v$ gives
$8/3-\sqrt{5/3}$ or $35/12-\sqrt{7/3}$, each less than $17/12$.

If layers 2 and 3 both contain at least two blocks, the counts above the
bases must be $(2,2,1)$. Here $1\le v\le2$ and $u_4=1$. When $v>u$,
use $R_4\le y_3+3/4$ as before. Otherwise
\[
 R_4\le\frac{41}{12}-2\sqrt{(v+1/2)/6}-\frac3{2v}
 \le \frac83-\sqrt{5/3}.
\]
The middle expression is increasing on $[1,2]$ since
$3/(2v^2)\ge3/8>1/3\ge1/\sqrt{6(v+1/2)}$.
This proves the exact upper bound for six effective blocks.

\subsection{The exceptional height at seven effective blocks}\label{sec:seven}
The relaxed $P_4(7)$ is too large. We use the actual layer counts.
The first two layers have bound $27/14-\sqrt{2/7}<7/5$. The same holds
for layer 3 if $v>u$, and otherwise $R_3\le P_3(7)$. We bound all higher
targets by $153/100<A_7$.

\parhead{A singleton in layer 2 or 3}
If layer 2 is a singleton use $1/14+A_6<153/100$.
Suppose layer 2 contains at least two blocks and layer 3 is a singleton.
Then $v=2,3,4$. If $v\le u$,
\[
 y_3+A_v\le\frac{27}{14}-2\sqrt{(v+1/2)/7}+A_v<\frac{153}{100},
\]
using $A_2=3/4$, $A_3=1$ and $A_4<117/100$.
If $v>u$, then
\[
 y_3\le y_2-\frac1{2u}\le\frac{13}{14}-\frac u7-\frac1{2u}
 \le\frac{13}{14}-\sqrt{2/7}<\frac25 .
\]
Only $v=4$ remains. For $u\ge11/3$ the middle bound decreases and is
already below $3/10$ at $11/3$. For $y_2\le0$ one has $y_3<0$.
In the remaining case $u<11/3$ and $y_2>0$, layer 2 consists of exactly
two blocks, with left pressure $q$ and left load $6-u$. If the rightmost
base ends at $r$, then $r\ge y_2$ and upper loads on all other bases
have nonpositive moment. Therefore
\[
 uy_2+(6-u)q\le\half-r\le\half-y_2.
\]
Subtract the centers of the two layer-2 blocks, which are at least
$y_2-\half$ and $q-\half$. The remaining total moment gives
\[
 4y_3\le1+(u-1)y_2+(5-u)q
 \le1+\frac{5-u}{2(6-u)}+\frac{3u-11}{6-u}y_2\le\frac75.
\]
Thus $y_3+A_4\le7/20+A_4<153/100$.

\parhead{At least two blocks in each of layers 2 and 3}
The six upper blocks leave $c=u_4\in\{1,2\}$. A fifth layer forces
layers 4 and 5 to be singletons with $c=2$, so $y_4+1-1/(2c)$ bounds
all remaining targets. If $c>v$, this is at most
$y_3+1-1/(2v)-1/(2c)$, bounded by the layer-3 argument.
If $v>u$ and $c\le v$, then $y_3<2/5$, $v\le3$, and the gain
$2-(c+1/2)/v-1/(2c)$ is at most 1.
For $u\ge v\ge c$, the bound becomes
\[
 4-\frac1{14}-\frac1{2c}
 -\left[\frac u7+\frac{v+1/2}{u}+\frac{c+1/2}{v}\right].
\]
Split $u/7$ in the ratio $5:1$. Apply the arithmetic--geometric mean
inequality to the larger portion with $v/u,(c+1/2)/v$ and to the smaller
portion with $1/(2u)$. The bracket is at least
\[
 3\sqrt[3]{5(c+1/2)/42}+2/\sqrt{84}.
\]
For $c=1,2$ the cube roots exceed $9/16,2/3$ respectively, and the last
term exceeds $13/60$. Both upper bounds are below $153/100$.
This completes the hand proof for $K\le7$.

\section{Algebraic witnesses and the remaining upper-bound case}\label{sec:algebraic}

For $8\le K\le19$ there are three tasks. We verify that the selected
height maximizes the relaxed expression \eqref{eq:Ah}, construct an
ordinary stack at that value, and exclude paths with increasing rightmost
load. The first two tasks use rational intervals. The last one needs the
cut estimates of Sections~\ref{sec:cuts}--\ref{sec:certificates}.

\subsection{Checking the algebraic comparisons}
For each $K$ and $1\le s\le K$, enclose the parameter solving $t_s=K$.
Let $S=10^{60}$. In integer units of $1/S$, propagate lower and upper
bounds $a_j,b_j$ for $t_j$ by
\[
 a_{j+1}=\floor{\frac{a_j^2}{b_{j-1}+S/2}},\qquad
 b_{j+1}=\ceil{\frac{b_j^2}{a_{j-1}+S/2}} .
\]
All endpoints here are nonnegative. For $s>1$ start with the bracket
$[0,K]$ for $t_1$. Test a midpoint using these directed bounds, taking
only a strict test to discard an interval. In case of a rounding tie, take
a two-sided neighborhood of the midpoint and verify strict tests at both
ends. After at most 140 bisections check that the upper evaluation at
the left endpoint is below $K$ and the lower evaluation at the right
endpoint is above it. Section~\ref{sec:small} proves uniqueness.
For $s=1$ take $t_1=K$ exactly.

Propagate once with the resulting interval for $t_1$, set $t_s=K$,
and evaluate \eqref{eq:Ah} by rational interval arithmetic. The enclosure
width is below $10^{-24}$. For $8\le K\le19$ the checked inequalities are
\begin{equation}\label{eq:selected}
 \max_{s\ne h,\ 1\le s\le K} P_s(K)< A_K,\qquad
 A_{K-1}+\frac1{2K}<A_K.
\end{equation}
Each comparison uses the upper endpoint on the left and the lower endpoint
on the right. At $K=5$ the square root used for the separate value is
bracketed by the integer square root of $30\cdot10^{80}$ and its successor,
divided by $10^{40}$. The same calculation checks the other heights for
$K=4,6,7$ with the explicit exception of $P_4(7)$. No comparison with a
relaxed height is used at $K=5$. Table~\ref{tab:spines} records the results.

\subsection{Realizing the load equations with unit blocks}
The following construction uses the spine, shield and bridge arrangement
of \cite{PZ,ZZC}. We include the details because balanced point loads alone
need not be realizable by a prescribed number of ordinary blocks.
Use the rational parameters in Table~\ref{tab:aux}. They were selected by
linear programming with the loads held fixed, then checked by interval
arithmetic. We describe the construction for $K\in\{4\}\cup\{6,\ldots,19\}$.

Number the spine from the bottom and write
\[
 a_k=t_{h+1-k},\quad a_{h+1}=0,\quad
 r_0=0,\quad r_k=r_{k-1}+1-\frac{a_{k+1}+1/2}{a_k},\quad
 l_k=r_k-1,\quad \omega_k=a_k-a_{k+1}-1 .
\]
For each $1\le k\le h$ place a block $B_k=[l_k,r_k]$ in layer $k$.
It sends $a_k$ downwards at $r_{k-1}$ to $B_{k-1}$, interpreting $B_0$
as the table. It receives $a_{k+1}$ at $r_k$ and $\omega_k$ at $l_k$
from above. Thus force balances by the definition of $\omega_k$, and the
moment equation about $l_k$ is
$a_k(r_{k-1}-l_k)=a_{k+1}+1/2$. The top spine endpoint is $A_K$.

In each layer $k=2,\ldots,h$ add a shield $C_k$ with center $x_k$.
The bridge $C_{h+1}$ is one block in layer $h+1$. A column of $\rho$
blocks with common center $p$ sits directly on $C_h$. Put the remaining
$\sigma=K-2h-\rho$ blocks in a column on the bridge. All contacts within
a column and at its foot act at the column center, with force equal to the
number of column blocks above the contact. Empty columns contribute
nothing.

Write $f_1=M_1=0$ and $\rho_k=\rho$ for $k=h$, zero otherwise. For
$2\le k\le h$ set
\begin{equation}\label{eq:shield}
\begin{split}
 f_k&=K+2-2k-a_k-\rho_k,\\
 M_k&=M_{k-1}+\omega_{k-1}l_{k-1}-x_k-\rho_k p,\qquad
 p_k=M_k/f_k .
\end{split}
\end{equation}
Shield $C_k$ sends $\omega_{k-1}$ at $l_{k-1}$ to $B_{k-1}$ and, for
$k>2$, sends $f_{k-1}$ at $p_{k-1}$ to $C_{k-1}$. It receives $f_k$ at
$p_k$ from $C_{k+1}$ and possibly a column. Its two balance equations
follow from $f_{k-1}+\omega_{k-1}=1+f_k+\rho_k$ and \eqref{eq:shield}.

The bridge sends $\omega_h$ and $f_h$ at $l_h$ and $p_h$. Their sum is
$1+\sigma$ and their moment is $Q=M_h+\omega_h l_h$. If $\sigma=0$ set
$x_{h+1}=Q$. Otherwise use the listed $x_{h+1}$ and center the top column
at $(Q-x_{h+1})/\sigma$. The bridge now balances. Counting gives
$h+(h-1)+1+\rho+\sigma=K$.

The interval checks cover each $\omega_k,f_k$ that is used, the incidence
of $r_{k-1}$ in $B_k$, of $l_{k-1}$ in $C_k$, of $p_k$ in both adjacent
shields or bridge, the two bridge contacts and each column foot.
They verify separation of $C_k$ from $B_k$, the left column from the
bridge and, if both columns extend to the same higher level, from the
right column. They also verify that the bridge and columns end before
$r_h$. All tests away from the explicitly imposed endpoint contacts are
strict. Equality in the force and moment equations follows algebraically
as above. No approximate equality is accepted.

\subsection{What a load increase costs}\label{sec:rise}
Put $(x)_+=\max(x,0)$ and define the positive moment of layer $k$ by
\begin{equation}\label{eq:phi}
 \Phi_k(t)=\sum_{\lambda_i=k}w_i(q_i-t)_+.
\end{equation}
The target test is
\begin{equation}\label{eq:target}
 R_k\ge L\quad\Longrightarrow\quad \Phi_k(L-1)\ge\half .
\end{equation}
Indeed the rightmost block starts at or beyond $L-1$, and
\eqref{eq:interior} applies. This is why we test all possible target layers.

\begin{lemma}[Increase in the rightmost load]\label{lem:rise}
If $v=u_{k+1}>u=u_k$ and $l=R_k-1$, then
\[
 \Phi_{k+1}(t)\le\pos{\Phi_k(t)-\half}\quad(t\ge l).
\]
\end{lemma}
\begin{proof}
The upper rightmost block cannot send all its load to the lower rightmost
block, whose total load from above is $u-1$. It therefore meets a support
ending at or before $l$. Its left endpoint is at most $l$, so all other
upper blocks end at or before $l$. For $t\ge l$ only that rightmost block
can contribute. The moment estimate of Lemma~\ref{lem:right} gives
\[
 v(y_{k+1}-t)\le u(y_k-t)-\half-(v-u)(t-l).
\]
Drop the last term, take positive parts, and use \eqref{eq:phi}.
\end{proof}

For the induction at $8\le K\le19$, a singleton second layer is covered
by \eqref{eq:selected} and the preceding size. For any other target
layer $s$, if there is no increase among $u_2,\ldots,u_s$, apply
Lemma~\ref{lem:stationary} and \eqref{eq:selected}. Thus the remaining
task is a \emph{strict} cut bound for paths with at least one increase
starting from layer 2 and with at least two blocks in layer 2. In this
case only the number $K-1$ of upper blocks matters. We now give a common
calculation for this task and the multi-base comparison at larger sizes.

\section{Propagation at two vertical cuts}\label{sec:cuts}

We first derive the bounds on continuous configurations. Integer
implementation and coverage of the cases are treated in
Section~\ref{sec:certificates}. The tables store upper bounds on combinations
of two values of the \emph{same} function $\Phi_k$. Keeping them together
helps because the two separate maxima can come from incompatible
configurations.

\subsection{Initial bound and cut propagation}
Suppose that $W$ blocks are above the bases, and put $K=W+1$.
The rightmost base ends at $r<1$. Every support point for layer 2 is at
most $r$, and only that base can support anything strictly to the right of
$r-1$. Its moment from above about $r-1$ is
$u_1(y_1-r+1)-1/2\le K(1-r)-1/2$.
By convexity of the positive part, combining the support forces of each
layer-2 block into its pressure can only decrease their positive moment.
Consequently
\[
 \Phi_2(r-1)\le K(1-r)-1/2,\qquad \Phi_2(r)=0 .
\]
Write $R=\max(r,1/(2K))$ and $A(R)=K(1-R)-1/2$. Convexity between the
two cuts and a slope bound of $W$ to the left give
\begin{equation}\label{eq:initial}
 \Phi_2(t)\le A(R)(R-t)_++[W-A(R)](R-1-t)_+ .
\end{equation}
If $r<1/(2K)$ then $A(R)=W$ and the same inequality follows directly
from $q_i\le r$. The true $R$ lies in $[0,1]$ and $0\le A(R)\le W$.
Allowing the full unit interval in the maximization is harmless.

For a step from layer $k$ to $k+1$ introduce the positive moment of the
individual contacts
\[
 G_k(t)=\sum_{\lambda_i=k,\ \lambda_j=k+1}F_{ji}(p_{ji}-t)_+.
\]
Terms with zero force are zero. Jensen's inequality gives
$\Phi_{k+1}(t)\le G_k(t)$. For one lower block $[l,r]$ with load $w$ and
pressure $q_i$, its contribution to $G_k(t)$ is bounded by
\begin{equation}\label{eq:chord}
 \begin{cases}
  0,& r\le t,\\
  (r-t)[w(q_i-l)-1/2],&l\le t\le r,\\
  w(q_i-t)-(l+1/2-t),&l\ge t.
 \end{cases}
\end{equation}
For the middle line take one incoming force at $p\in[l,r]$. The
difference $(p-l)(r-t)-(p-t)_+$ is $(p-l)(r-t)$ if $p\le t$
and $(r-p)(t-l)$ otherwise, using $r-l=1$. Both are nonnegative.
Multiply by the force and sum over the incoming contacts.
By \eqref{eq:balance}, $\sum_j F_{ji}(p_{ji}-l)=w(q_i-l)-1/2$,
with zero-force terms omitted. This gives the middle line. Outside
the interval the positive part is affine on every contact, giving
the other two lines as equalities. The formulas agree at the boundaries.

\subsection{Signed moments retain the geometry of a common group}
For a subset $I$ of layer $k$, let
\[
 S_I(z)=\sum_{i\in I} w_i(q_i-z),\qquad
 E_{A,\mathcal R}(t,p)=
 pS_{A\cup\mathcal R}(t+p-1)+(1-p)S_{\mathcal R}(t+p).
\]
A single block in a subscript denotes its singleton set. Let $A$ be the
unique block whose interior contains $t$, if there is one, and put
$p=r_A-t$. Otherwise put $A=\varnothing$ and $p=0$. Let $\mathcal R$
be the set of blocks starting at or to the right of $t$.
The expression $E$ is $pS_A(t+p-1)+S_{\mathcal R}(t)$ by affinity.
Thus \eqref{eq:chord} gives
\begin{equation}\label{eq:Esigned}
 G_k(t)\le E_{A,\mathcal R}(t,p)-p/2-\sum_{i\in\mathcal R}(x_i-t).
\end{equation}
All other blocks end at or before $t$. The equality of the two forms of
$E$ will permit rounding $p$ before bounding the signed moments.

The second cut is $\tau=t+1+h$ for $0\le h\le1$. Here $h$ is a cut
offset, unrelated to the spine height. We bound
\[
 P_{\beta,h}^{k+1}(t)=\alpha\Phi_{k+1}(t)+\beta\Phi_{k+1}(\tau),
 \qquad 0\le\beta\le1,\quad \alpha=1-\beta .
\]
If $\mathcal R$ is empty, the second term vanishes and we may use
$\alpha p[S_A(t+p-1)-1/2]$. In a step known to have an increase of the
rightmost load we instead use
$\alpha(\Phi_k(t)-1/2)_+$ from Lemma~\ref{lem:rise}, since
$R_k-1\le t$. This improved inequality concerns $\Phi_{k+1}$ itself.
No stronger assertion about the individual contact moment is needed.

If $\mathcal R$ is nonempty, let $B$ be its leftmost block. Use the
following two cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $l_B\ge t+h$, take $D=B$ and $\mathcal D=\mathcal R$.
Set $q=\min(1,l_D-t-h)$ and $s=h+q$. Then $s\ge p$.
\item If $l_B<t+h$, then $B$ ends strictly before $\tau$.
If $\mathcal R=\{B\}$, bound the result by $\alpha$ times a valid
single-cut upper bound on $\Phi_{k+1}(t)$, computed first with $h=\beta=0$.
Otherwise put $\mathcal D=\mathcal R\setminus\{B\}$ and let $D$ be
its leftmost block. Define $q,s$ as in (i). Now $s\ge p+1$ since
$l_D\ge t+p+1$ and $p<h$.
\end{enumerate}
In the cases with $D$ defined, abbreviate
$E=E_{A,\mathcal R}(t,p)$ and
$E'=E_{D,\mathcal D\setminus\{D\}}(\tau,q)$.
Table~\ref{tab:cutcases} gives upper bounds $X,Y$ for the contributions at
$t,\tau$. Use $\alpha X+\beta Y$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}ccll@{}}
\toprule
Case & $|\mathcal D|$ & $X$ & $Y$\\
\midrule
(i) & $1$ & $E-p/2-s-1/2$ & $q[S_D(t+s)-1/2]$\\
(i) & $\ge2$ & $E-p/2-2s-2$ & $E'-3q/2-1/2$\\
(ii) & $1$ & $E-p/2-p-s-1$ & $q[S_D(t+s)-1/2]$\\
(ii) & $\ge2$ & $E-p/2-p-2s-5/2$ & $E'-3q/2-1/2$\\
\bottomrule
\end{tabular}
\caption{Signed bounds at the two cuts. In case (ii), $B$ is left of the
second cut. Its self-weight still contributes to the first deduction.}
\label{tab:cutcases}
\end{table}

To verify the $X$ column, the first block in $\mathcal D$ has center at
least $t+s+1/2$, and the next one, if present, has center at least
$t+s+3/2$. In (ii) the center of $B$ is at least $t+p+1/2$ as well.
Dropping further deductions only enlarges the bound.
For $Y$, when $q<1$ the right end of $D$ is $\tau+q$. The next block
starts at or beyond $\tau+q$, so its self-weight costs at least $q+1/2$.
If $q=1$ then $l_D\ge\tau$ and the same algebra deducts only $1/2$ for
$D$ instead of $x_D-\tau\ge1/2$. This proves the table including $q=0$.
At $h=0$ case (ii) cannot occur.

\subsection{Covering continuous offsets with a finite grid}\label{sec:round}
Take an integer $G\ge1$ and offsets $h$ with $Gh$ integral. Round $Gp$
and $Gq$ to adjacent integers using the same uniform number $U\in[0,1)$,
by replacing $p$ with $p'=\lfloor Gp+U\rfloor/G$, and similarly for $q$.
This is a convex-combination argument. No random sampling enters the
computation. Both means are unchanged and each variance is at most
$1/(4G^2)$. The common rounding preserves $h+q'\ge p'$ in (i) and
$h+q'\ge p'+1$ in (ii).

Keep the actual block sets fixed. As a polynomial in $p$, the only
quadratic term in $E$ is $-w_Ap^2$, taken as zero for an absent block.
The corresponding quadratic term at the other cut is $-w_Dq^2$.
All deductions in Table~\ref{tab:cutcases} are affine. Indeed
$E=pS_A(t+p-1)+S_{\mathcal R}(t)$ with a fixed set $\mathcal R$,
so its loss in expectation is exactly
$w_A(\mathbb E[(p')^2]-p^2)$. The same calculation for $D$ gives
$w_D(\mathbb E[(q')^2]-q^2)$. No $p'q'$ term occurs. Dependence of
the two roundings preserves the order constraints without changing
either loss. If $m$ bounds the total load of the current layer, the
weighted loss is at most
\begin{equation}\label{eq:error}
  \frac{\alpha w_A+\beta w_D}{4G^2}\le\frac m{4G^2}.
\end{equation}
The same proof with a missing term covers the case of no right block. The
special increase bound has no geometric variable to round. In the zero
second-moment case in (ii), the preceding single-cut computation already
includes its own error. Adding another nonnegative allowance is safe.

It follows that the maximum of the rounded expressions plus
\eqref{eq:error} is an upper bound for the continuous step. The rounded
offsets need not describe realizable blocks. The geometric inequalities
were used on the actual blocks \emph{before} rounding. In particular,
$p'=0$ may occur with $A$ present, but $p'>0$ guarantees its presence.

\subsection{Turning signed expressions into stored upper bounds}
In the rest of the section $p,q$ refer to grid values and all functions on
the right refer to layer $k$. For any subset of mass at most $b$ one has
\begin{equation}\label{eq:subslope}
 S_I(z)\le \inf_{x\ge z}\{\Phi_k(x)+b(x-z)\}.
\end{equation}
This follows from the signed slope and $S_I(x)\le\Phi_k(x)$. The same
bound applies to a positive-part sum over the subset. For a single block
use $b=m-c+1$ when the layer contains at least $c$ blocks. A subset
omitting a known block has $b=m-1$.

First bound $E$ by the stored estimate on
\begin{equation}\label{eq:T}
 T_p(t)=p\Phi_k(t+p-1)+(1-p)\Phi_k(t+p).
\end{equation}
One can alternatively bound each term separately and take the smaller
answer. In the latter estimate when $p>0$ the group $\mathcal R$ excludes
$A$, allowing \eqref{eq:subslope} with $b=m-1$. If $p=0$ and
$\mathcal R$ is a singleton, use the single-block bound. Treat $E'$ in
the same way. These rules suffice for the unit-distance calculation.
Relaxing a subset bound to the full $\Phi_k$ always remains valid.

\parhead{Merging the two signed terms of a common group}
In case (i), let $z=t+p-1$ and
\[
 a=\alpha p,\qquad b=\alpha(1-p)+\beta q,\qquad
 \Delta=\frac{\beta q(s-p)}{b}\quad(b>0).
\]
When $\mathcal R=\{B\}$ the positive terms, before the self-weight
deductions, combine \emph{exactly} as
\begin{equation}\label{eq:fusion}
 aS_{A\cup\mathcal R}(z)+bS_{\mathcal R}(z+1+\Delta).
\end{equation}
To verify the merge, keep exactly the same $\mathcal R$ in both terms.
After separating the term in $a$, for $b>0$ the common part is
\[
 \alpha(1-p) S_{\mathcal R}(t+p)+\beta q S_{\mathcal R}(t+s)
     = b S_{\mathcal R}(t+p+\Delta).
\]
This follows by expanding $S_{\mathcal R}(x)$ as the group
moment minus $x$ times the group mass. The two coefficients are
nonnegative, their sum is $b$, and $t+p=z+1$. A different group in
either term could change both slope and intercept. If $|\mathcal R|\ge2$,
retain the additional term
$\beta(1-q)S_{\mathcal R\setminus\{B\}}(t+s+1)$, bounded by
\eqref{eq:subslope} with $m-1$. If $b=0$ omit the second term of
\eqref{eq:fusion}. In all cases keep the original deductions.

To bound \eqref{eq:fusion}, normalize by $a+b$ and use a stored pair of
cuts with offset $\Delta$ and weight $b/(a+b)$. For two neighboring
weights the true expression is affine in the weight. For two neighboring
offsets it is affine for the signed group and convex after replacement by
positive parts. Linear interpolation of upper bounds is therefore safe
in either coordinate. If $\Delta$ exceeds the largest stored offset $h_*$
one may use $h_*$. Since the right group is nonempty, its signed slope is
at most $-1$, and a further deduction $b(\Delta-h_*)$ is valid. The
deduction is made for the signed expression before passing to the
positive-part table. Another valid estimate uses \eqref{eq:subslope} for
a singleton at its merged position. When $a=0$, only one signed term
remains and neighboring single-cut bounds suffice.

The calculations for sizes 36 through 42 use the merged joint bound for
a single right block with $p>0$. For sizes 43 and 44 the code also uses
the signed-slope deduction, the bound at a merged single position, and
the merge for several right blocks. In all cases a separate-term estimate
remains available, so the smaller of the applicable bounds can be used.

\subsection{Two blocks with known total mass}\label{sec:exacttwo}
A final refinement is used at size 44. When there are exactly two blocks
in a layer and the total mass equals $m$, the whole signed moment $S$
has slope exactly $-m$. For a single-cut bound $U_0$ on $\Phi_k$ this gives
\begin{equation}\label{eq:full}
 S(z)\le \min_{x\le z}\{U_0(x)-m(z-x)\},
\end{equation}
where the minimum can be restricted to available grid points. If
$U_{\beta,h}$ bounds $P_{\beta,h}^{k}$, for $h'\ge h$ we also have
\begin{equation}\label{eq:fullpair}
 \alpha S(z)+\beta S_I(z+1+h)
 \le U_{\beta,h'}(z-(h'-h))-\alpha m(h'-h).
\end{equation}
In fact, for $\delta=h'-h\ge0$ one has
$S(z-\delta)=S(z)+m\delta$ and
$(z-\delta)+1+h'=z+1+h$. Replace the two signed moments at these
shifted arguments by the respective positive-part moments, then subtract
$\alpha m\delta$. This proves \eqref{eq:fullpair}. Using only an upper
bound on the mass in that subtraction could remove too much.
We may repeat this operation and also take the separate bound using
\eqref{eq:full}. These improved estimates can be negative.
They are valid only when the first signed group is the entire layer or
its coefficient is zero.

Here are the uses of this fact in Table~\ref{tab:cutcases}. With one
right block and $p>0$, $A$ is present, so the first group is the whole
layer. When $p=0$ the first coefficient vanishes and the ordinary
single-block estimate suffices. With two right blocks, $A$ is absent,
so only $p=0$ is needed. In (i), the first group in $E'$ is then the
whole layer. In (ii), only one block is left for the second cut.
The empty-right case always uses a single-block bound. At weight 1
the first coefficient is zero and the ordinary single-cut column
is used. This accounts for endpoint rounding as well as physical
endpoint contacts.

\section{Integer certificates and proofs of the theorems}\label{sec:certificates}

The only continuous variables discretized in the upper-bound calculation
are cut locations, weights of convex combinations, geometric offsets and
the initial parameter $R$ of \eqref{eq:initial}. Each use of a grid below
comes with an inequality on the intervening real values.

\subsection{The finite assertion}
For $7\le n\le44$ let $L_n$ be the reach of the verified rational
single-base witness on $n$ blocks. Define
\begin{equation}\label{eq:threshold}
 a_n=\floor{10^8 L_n},\qquad
 T_n=\frac{\floor{U a_n/10^8}}{U},
\end{equation}
where the integer scale $U$ is specified below. Thus $T_n\le L_n$.
The following form specifies the quantifier used later for singleton layers.
\begin{proposition}[Upper assemblies]\label{prop:finite}
For $7\le n\le44$, every stack with $n-2$ blocks above its bases and at
least two blocks in layer 2 satisfies $d<T_n$. The number of bases is
arbitrary.
\end{proposition}
Here $n$ is an \emph{index for the calculation}. It is the total size
only in the two-base case. Every such stack has $W=n-2$, $K=n-1$ and the
same initial inequality \eqref{eq:initial}. Its bases end before 1,
which is below each $T_n$.

Each rational witness is encoded with common denominator $D>0$. Store
$\lambda_i,X_i=Dx_i$ and the triples $(j,F,M)$ with $F=D F_{ij}$ and
$M=D M_{ij}$. The sentinel $j=n$ represents the table in the zero-based
data files. With $F>0$ the contact location is $M/F$. The integer tests
for an incidence with block $i$ and for the table are respectively
\[
                  2|DM-FX_i|\le FD,\qquad M\le0 .
\]
Test the inequality at both incident blocks, and test the table sign
instead of the lower incidence at the table. The verifier checks layers,
same-layer separation, unique base, absence of duplicate edges, the two
balances after multiplication by $D$, and the largest right endpoint.
All unlisted entries are zero. The sources of the witnesses and the
commands for checking them are given in Appendix~\ref{sec:rep}. The
witnesses need not be optimal.

\subsection{Table invariant and arithmetic}\label{sec:invariant}
For a fixed interval of initial $R$ and a branch of the layer-count
conditions, maintain integer upper bounds divided by $U$ for
$P^k_{\beta,h}(t)$. Write $T$ for the target threshold, either $T_n$
or the downward rounding of $A_K$ used for the increases. The locations
are $t_i=T-1+i/G$. The columns use $\beta=d/J$ for $0\le d<J$.
At $\beta=1$ shift the single-cut column to $t+1+h$. The following
selections specify the two versions.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Version & $i$ & $h$ & $U$\\ \midrule
Unit distance & $-4G,\ldots,3G$ & $0$ & $10^7G$\\
Variable distance & $-4G,\ldots,2G$ & $\ell g/G$, $0\le\ell\le H$ & $10^6G$\\
\bottomrule
\end{tabular}
\end{center}
Here $g,H$ are integers and $gH\le G$. All physical distances on the
grid and $1/2$ are exactly representable.

\parhead{Initialization}
Maximize the right side of \eqref{eq:initial} over the current closed
interval of $R$. On $R\le t$ it is zero. On $t\le R\le t+1$ it is
$(K-1/2-KR)(R-t)$, a concave quadratic whose vertex is
$(K-1/2+Kt)/(2K)$. On $R\ge t+1$ it is
$K-1/2-KR+W(R-1-t)$, of slope $-1$. Endpoints, breakpoints and the vertex
when present suffice. Take an upward integer bound at each location and
form the weighted sums, rounding up. It is valid to maximize the two
locations separately at this stage.

\parhead{One step}
Let $m$ be a bound on the total mass and $c$ a lower bound on the
current number of blocks. Use the preceding section to maximize over
$p=j/G,q=k/G$ with $0\le j,k\le G$ and the indicated order constraints.
Use zero as an additional candidate. For a step in the unit-distance
version, one may use just the single-block bounds for the single
terms and \eqref{eq:T} for each $E$. The bound for $T_p$ is the smaller
of the separate estimate and the interpolation between the two
neighboring weights at the unit offset. In the variable-distance version
use the extra group and merged bounds stated there.

With $t,h,\beta$ fixed, the unmerged estimates in each row of
Table~\ref{tab:cutcases} split into a function of $j$ plus a function
of $k$. The ordering conditions impose a lower bound on $k$ at fixed $j$.
A suffix maximum thus covers all eligible $k$. If the bound is refined by
a merge, such a suffix can be discarded only when the unmerged upper
bound for its \emph{entire} range is already no larger than the current
maximum. Traversing $k$ first and using a prefix of $j$ gives the other
implementation. This pruning does not use a physical realizability test.

After taking the maximum, round up and add
$\lceil mU/(4G^2)\rceil$ integer units. Equation~\eqref{eq:error}
justifies the addition. For a real-valued upper table $V$ on a function
with slopes in $[-b,0]$, the operation
\begin{equation}\label{eq:cap}
              V(x)\ \gets\ \min_{y\ge x}\{V(y)+b(y-x)\}
\end{equation}
over grid locations preserves the upper bound. Use $b=m-c$ on the new
layer, or the relevant subset bound in \eqref{eq:subslope}. Extrapolate
to the left by the slope limit and to the right by a constant. We may
also take the smaller of a new joint estimate and the corresponding
convex combination of the single-cut estimates. Increasing $h$ can only
decrease the true positive-part sum, so estimates for smaller offsets
are also valid at larger ones. The signed estimates in
\eqref{eq:full}--\eqref{eq:fullpair} are made separately from the
ordinary columns.

\parhead{Branch and interval acceptance}
A branch tests the single-cut entry at $i=0$ in each layer, including
its starting layer. A value below $U/2$ excludes a target at that level
by \eqref{eq:target}. For $m\le c$ there is no higher layer in that
branch. Otherwise a transition changes $m$ to $m-c$, so the process
terminates. When an initial interval cannot be certified, bisect it at
the integer midpoint in units of $1/U$. The closed children cover their
parent including the midpoint. Accept only when both children pass.
An unresolved interval at the depth limit or with no internal grid point
causes failure. The interval at the root is $[0,1]$. The tables report
the largest retained test value over successful leaves. Values in
abandoned parent intervals play no role.

\subsection{Paths with an increase and proof of Theorem~\ref{thm:fixed}}
For $7\le K\le19$ take $W=K-1$ and use the unit-distance version.
Use \eqref{eq:threshold} with the rational lower endpoint of the
$A_K$ enclosure in place of $L_n$. Put $c=2$ for layer 2 and $c=1$
thereafter. Let $\mathcal T$ denote the ordinary transition and
$\mathcal T_+$ the transition using Lemma~\ref{lem:rise} in the
empty-right case. Maintain an unrestricted table $P$ and a table $J^+$
for paths with at least one increase since layer 2. Start with
\eqref{eq:initial} for $P$ and zero for $J^+$, whose initial set is empty.
The update is entrywise
\begin{equation}\label{eq:riseupdate}
 P'=\mathcal T(P),\qquad
 (J^+)'=\min\{P',\ \max(\mathcal T(J^+),\mathcal T_+(P))\}.
\end{equation}
Every relevant path either had an increase earlier or has one at the
current step. This explains the maximum. All such paths also satisfy
the unrestricted bound, explaining the minimum. Test $J^+$ after each
step. Table~\ref{tab:spines} gives $2\,\mathrm{peak}<U$ in every run.
At $K=19$ the largest bound is $319085531/640000000<1/2$.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
The base cases $K\le7$ were established in Section~\ref{sec:small}.
Induct on $K$. A target in layer 1 ends before 1. If layer 2 is a
singleton, use Lemma~\ref{lem:right}, the preceding size, and
\eqref{eq:selected}. Otherwise fix any target layer and examine the
rightmost loads only up to that layer. With no increase, use
Lemma~\ref{lem:stationary} and \eqref{eq:selected}. With an increase,
\eqref{eq:riseupdate} and the strict cut tests give a reach below $A_K$.
Section~\ref{sec:algebraic} realizes $A_K$ and Lemma~\ref{lem:extend}
supplies extra bases. Strict growth of $\Root$ now gives the two
consequences by maximizing over $B$.
\end{proof}

\subsection{All paths and the first singleton}
For the all-path calculation use the unit-distance version at
$7\le n\le35$, and variable distance above that. For $n\le43$ start
with $m=n-2$ and $c=2$ in layer 2. Down to the specified depth of
branching, meaning through layer $d_0$ as counted from the table,
split off the first singleton in each layer $k\ge3$ where no earlier
singleton has been taken. In the complementary branch use $c=2$.
Beyond $d_0$, or after a singleton has been taken, use $c=1$ and no
more splits.

Suppose a singleton has integer load $a$ with $1\le a\le m$ and pressure
$y$. For every available position $x$,
\[
 ay\le ax+\Phi_k(x)\le ax+U_0(x).
\]
Thus $b_a=\min_x\{ax+U_0(x)\}$ bounds $ay$. Its contribution at $t$ is
at most $(b_a-at)_+$. Use the same $a$ for both cuts, maximize the
weighted sum over all allowed integers, and intersect with the old
upper table by taking the smaller bound. This covers any singleton
although its mass and pressure are unknown. For variable distance, if
the combined branch fails, the implementation may try the two integer
ranges separated at $\lfloor 4m/5\rfloor$. Only the lower range reduces
the remaining budget to $\lfloor 4m/5\rfloor$, and both ranges must pass.

This proves coverage through 43. The integer runs in
Tables~\ref{tab:unit} and~\ref{tab:wide} all give a strict cut bound.
The closest variable-distance comparison is the size-42 test
$47999678/96000000$, with a gap of $322/96000000$ below $1/2$
after all upward error allowances.

\subsection{The size-44 branch}\label{sec:44}
Write $\mathcal C(n)$ for the assertion of
Proposition~\ref{prop:finite} at index $n$. At 44, we need numerical
upper bounds for smaller single-base optima. The equality
$D(a)=\Root(a)$ supplies none. Instead we use the previously proved
$\mathcal C(a+1)$ for $a+1\le43$, as shown in Figure~\ref{fig:dependence}.

\begin{figure}[H]\centering
\begin{tikzpicture}[
  cell/.style={rectangle,rounded corners=2.5pt,draw=muted!60,fill=papergray,
    text=ink,inner xsep=5pt,inner ysep=5pt,text width=6.55cm,align=center,font=\small},
  result/.style={cell,fill=pale,draw=sea,text width=9.8cm},
  arrow/.style={-{Stealth[length=2.2mm,width=1.5mm]},line width=.75pt,draw=sea},
  x=1cm,y=1cm]
\node[cell] (small) at (-3.75,0)
 {\textbf{Small sizes}\\
  Theorem~\ref{thm:fixed} and intervals for $A_a$\\
  give $V_a$ for $1\le a\le19$.};
\node[cell] (cuts) at (3.75,0)
 {\textbf{Earlier cut bounds}\\
  $\mathcal C(n)$ gives $d<T_n\le L_n$\\
  for $21\le n\le43$.};
\node[result] (rec) at (0,-1.86)
 {\textbf{Upper bounds for single-base stacks}\\
 $V_a=\max\{V_{a-1}+1/(2a),L_{a+1}\}$ for $20\le a\le42$};
\draw[arrow] (small.south) -- (small.south|-rec.north);
\draw[arrow] (cuts.south) -- (cuts.south|-rec.north);
\node[cell] (single) at (-3.75,-3.75)
 {\textbf{First singleton}\\
  Use its pressure and $V_a$ in\\
  the strict test \eqref{eq:singlecut}.};
\node[cell] (pair) at (3.75,-3.75)
 {\textbf{Index 44}\\
  Witness $L_{44}$, threshold $T_{44}$,\\
  three cases for the initial widths.};
\draw[arrow] (rec.south-|single.north) -- (single.north);
\draw[arrow] (pair.west) -- (single.east);
\node[result] (claim) at (0,-5.64)
 {\textbf{The index-44 cut bound $\mathcal C(44)$}\\
  With $42$ upper blocks and $n_2\ge2$, every target has $d<T_{44}$.};
\draw[arrow] (single.south) -- (single.south|-claim.north);
\draw[arrow] (pair.south) -- (pair.south|-claim.north);
\end{tikzpicture}
\caption{Dependencies of $\mathcal C(44)$. Arrows point to claims that use
the inputs. No size-44 bound enters the recursion for $V_a$.}
\label{fig:dependence}
\end{figure}

Define upper bounds $V_a$ on $\Root(a)$ for $a\le42$. Through 19 take
the upper endpoints from the algebraic calculation. For $20\le a\le42$
use
\begin{equation}\label{eq:singletonV}
                 V_a=\max\{V_{a-1}+1/(2a),\ L_{a+1}\}.
\end{equation}
A single-base stack of $a$ blocks either has one block in layer 2, when
the first bound follows from Lemma~\ref{lem:right}, or has several. In
the latter case it has $a-1$ upper blocks and so satisfies the calculation
at $n=a+1$ already proved. Equivalently one may add an isolated base to
apply the two-base case at $a+1$. The base itself ends before 1.
Thus induction on $a$ gives $\Root(a)\le V_a$. Compute the recursion
with rational numbers, then round
each result upward to a multiple of $10^{-9}$.

Partition the size-44 test by an initial run of $i$ two-block layers
starting at layer 2, stopped at two such layers. The three cases are
\[
\begin{array}{c|l}
 i=0 & n_2\ge3\\
 i=1 & n_2=2,\quad n_3\ne2\\
 i=2 & n_2=n_3=2,
\end{array}
\]
where $n_j$ counts the blocks of layer $j$. Earlier termination needs only
the tests at occupied layers. Throughout the prescribed two-block run,
$m$ starts at exactly 42 and decreases by exactly two. Hence the signed
refinement in Section~\ref{sec:exacttwo} applies there. For $i=1,2$ the
first layer after the run may be a singleton, of known load $a=m$.
In particular $i=1$ includes $n_3=1$ with $a=40$. A singleton in layer 2
is excluded by hypothesis. In layers $k>2+i$ through $d_0=9$ test
every integer $1\le a\le m$ for a first singleton.
On the nonsingleton continuation use $c=3$ if $i<2$ and $k=2+i$, and
$c=2$ otherwise through $d_0$. After $d_0$ use $c=1$.

A singleton and everything above it form a rooted stack on a table
ending at its pressure. Thus its entire branch is excluded if
\begin{equation}\label{eq:singlecut}
                 \min_x\{ax+U_0(x)\}+aV_a<aT_{44}.
\end{equation}
For each required integer $a$ this strict comparison replaces further
transitions in the singleton branch. Failure triggers interval refinement
or an inconclusive exit. No upper bound of index 44 enters
\eqref{eq:singletonV}. All three cases pass, including all their
singleton tests, as recorded in Table~\ref{tab:wide}.
This completes the proof of Proposition~\ref{prop:finite}.

\begin{proof}[Proof of Theorem~\ref{thm:equality}]
For $K\le19$ use Theorem~\ref{thm:fixed} and strict growth.
Let $20\le K\le43$. A target in layer 1 reaches less than 1. With one
block in layer 2 the upper assembly reaches at most
$\Root(K-1)+1/(2K)\le\Root(K)$. With at least two, take $n=K+1$ in
Proposition~\ref{prop:finite}. Its strict bound gives
$d<T_{K+1}\le L_{K+1}\le\Root(K+1)$.
Apply attainment from Lemma~\ref{lem:extend} to retain strictness after
taking a supremum. The lower bound $\Root(K)$ follows by padding.
Finally $B\ge2$ and $N\le44$ imply $K\le43$ and $K+1\le N$.
Hence every such base count has strictly smaller optimum than $\Root(N)$.
For $N=1$ there is no other base count.
\end{proof}

\section{Geometry near the optimum}\label{sec:stability}
Paterson and Zwick \cite[p.~4]{PZ} observed apparent uniqueness of the
support positions in their optimal examples. We prove this for a finite
range and control nearby stacks. Our tolerance is absolute. The relative
threshold in \cite[Theorem~30]{ZZC} is different.

\begin{theorem}[Rightmost chain near the optimum]\label{thm:stability}
Let $3\le K=N-B+1\le19$ and $\varepsilon=1/25000$. Take $h$ from
Section~\ref{sec:intro}, with $h=2$ for $K=3$ and $h=3$ for $K=5$.
In any balanced stack with $d\ge A_K-\varepsilon$, exactly one block
has right endpoint at least $A_K-\varepsilon$. It lies in layer $h$.
Its geometric support set consists of the rightmost blocks in
layers 1 through $h$, including the block itself. In particular the
stack is spinal, even if point contacts carrying zero force are counted.
Moreover,
\begin{equation}\label{eq:near}
 R_{k+1}-R_k>1/50\quad(1\le k<h),\qquad
 \sum_{\substack{\text{bases }i\\\text{except the rightmost}}}(w_i-1)
       \le 2K^2(A_K-d).
\end{equation}
At equality $d=A_K$, the rightmost chain has unique positions and loads,
and every other base carries only its own weight.
\end{theorem}

\begin{proof}
Call a layer eligible when $R_s\ge A_K-\varepsilon$.
We first show that only $s=h$ is eligible and that the loads through
that layer satisfy $K\ge u_2\ge\cdots\ge u_h$.

\parhead{Small sizes}
For $K=3$ only the case of two blocks in layer 2 is eligible,
and $u_2=1$. For $K=4$ only layer 2 is eligible. In particular, when
$v=u_3>u_2$ the bound on $R_3$ loses at least $1/(2v)\ge1/6$
from the layer-2 estimate by \eqref{eq:right}. For $K=5$ we need
$s=3$ and $v=1$. For $K=6,7$ we need $s=3$ and $v\le u_2$.
The respective upper bounds on the excluded cases in
Section~\ref{sec:small} are
\[
      11/12,\qquad29/25,\qquad13/10,\qquad17/12,\qquad153/100 .
\]
All are strictly below $A_K-\varepsilon$. In the closest comparison,
the hand enclosure gives $A_7>1.53004$.

\parhead{Sizes 8 through 19}
Let $P$ be the integer peak of the increase calculation and $U$ its scale.
The three differences in Table~\ref{tab:stability} are
\[
 g_H=A_K-\max_{s\ne h} P_s(K),\qquad
 g_S=A_K-A_{K-1}-1/(2K),\qquad
 g_I=\frac{1/2-P/U}{K-1},
\]
where $1\le s\le K$. Each exceeds $\varepsilon$. The first two
are certified by the interval method of Section~\ref{sec:algebraic}.
They exclude a different height on a nonincreasing path and any
singleton in layer 2. For a path with an increase let $T\le A_K$ be
the threshold in the increase run. The slope of $\Phi_s$ is in
$[-(K-1),0]$, so an eligible target gives
\[
 \frac PU\ \ge\ \Phi_s(T-1)
 \ \ge\ \Phi_s(R_s-1)-(K-1)(T-R_s)_+
 \ \ge\ 1/2-(K-1)\varepsilon ,
\]
contrary to $g_I>\varepsilon$. This also explains why no rounding-up
of $T$ is needed.

\newcommand{\rowsstability}{8 & 4 & 3 & 25825 & 38961 & 15813\\
9 & 4 & 5 & 16665 & 28210 & 11900\\
10 & 4 & 5 & 3125 & 21853 & 8861\\
11 & 5 & 4 & 9028 & 26199 & 6414\\
12 & 5 & 6 & 15471 & 24645 & 4622\\
13 & 5 & 6 & 7836 & 20955 & 3167\\
14 & 5 & 6 & 783 & 17993 & 1999\\
15 & 6 & 5 & 5768 & 21346 & 2019\\
16 & 6 & 7 & 10799 & 19696 & 1268\\
17 & 6 & 7 & 6337 & 17643 & 660\\
18 & 6 & 7 & 2128 & 15894 & 232\\
19 & 7 & 6 & 1853 & 16243 & 79\\
}
\begin{table}[H]\centering\small
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$K$ & $h$ & Next height & $10^6 g_H$ & $10^6 g_S$ & $10^6 g_I$\\
\midrule
8 & 4 & 3 & 25825 & 38961 & 15813\\
9 & 4 & 5 & 16665 & 28210 & 11900\\
10 & 4 & 5 & 3125 & 21853 & 8861\\
11 & 5 & 4 & 9028 & 26199 & 6414\\
12 & 5 & 6 & 15471 & 24645 & 4622\\
13 & 5 & 6 & 7836 & 20955 & 3167\\
14 & 5 & 6 & 783 & 17993 & 1999\\
15 & 6 & 5 & 5768 & 21346 & 2019\\
16 & 6 & 7 & 10799 & 19696 & 1268\\
17 & 6 & 7 & 6337 & 17643 & 660\\
18 & 6 & 7 & 2128 & 15894 & 232\\
19 & 7 & 6 & 1853 & 16243 & 79\\

\bottomrule
\end{tabular}
\caption{Strict lower bounds in millionths. The next height maximizes
the relaxed expression over $s\ne h$. Each of the last three entries
exceeds 40. The file \code{audit/stability.py} checks this table.}
\label{tab:stability}
\end{table}

Thus all eligible blocks are in one layer. Its disjoint interiors give
uniqueness. We next quantify two losses along this chain.

\parhead{Loss from the loads}
Put $a_1=K$, $a_j=u_j$ for $2\le j\le h$, $a_{h+1}=0$, and let
\[
 F(a)=\sum_{k=1}^h\frac{a_{k+1}+1/2}{a_k}.
\]
Use $a_j^*=t_{h+1-j}$ from \eqref{eq:loads} for $1\le j\le h$,
with the two exceptions
\[
 K=3:\ (a_1^*,a_2^*)=(3,1),\qquad
 K=5:\ (a_1^*,a_2^*,a_3^*)=(5,\sqrt{15/2},1).
\]
In those cases $a_h=1$ is fixed. For five the remaining variable
minimizes $a_2/5+3/(2a_2)$ at the indicated value. There is no free
variable at three. In all cases $a^*_{h+1}=0$, $A_K=h-F(a^*)$ and
$F$ is stationary at $a^*$ in the free logarithmic variables.

For $k<h$ write $r_k=a_{k+1}/a_k$, $r_k^*=a^*_{k+1}/a^*_k$ locally
for the load ratios. Set $\xi_k=\log(a_k/a_k^*)$ for $1\le k\le h$
and $\psi(z)=e^z-1-z$. Expanding the exponentials and cancelling the
linear terms by stationarity gives
\begin{equation}\label{eq:expdefect}
 F(a)-F(a^*)=
 \sum_{k<h} r_k^*\psi(\xi_{k+1}-\xi_k)
       +\sum_{k=1}^h\frac{\psi(-\xi_k)}{2a_k^*}.
\end{equation}
All terms are nonnegative. The left side is at most $A_K-d$ by
\eqref{eq:stationary}. By the verified load drops in
Section~\ref{sec:algebraic} and the two special lists above,
$a_k^*-a_{k+1}^*\ge1$ and $a_h^*\ge1$. Thus
$1/19\le r_k^*\le18/19$ for $k<h$. If $r_k\ge99/100$, then
\[
 z=\log(r_k/r_k^*)\ \ge\ 1-r_k^*/r_k>1/25,\qquad
 r_k^*\psi(z)\ \ge\ z^2/38>1/23750>\varepsilon.
\]
This contradicts \eqref{eq:expdefect}. Hence $1-r_k>1/100$ throughout.

\parhead{Loss from the support points}
Set $Y_1=0$, $Y_k=y_k$ for $2\le k\le h$, $Y_{h+1}=R_h$ and
\[
 D_k=Y_k+1-\frac{a_{k+1}+1/2}{a_k}-Y_{k+1},\qquad
 C_1=(K-u_1)(1-R_1)-u_1y_1,\qquad C_k=0\quad(k>1).
\]
For $k<h$ take moments about $l=R_k-1$ as in Lemma~\ref{lem:right}.
This time retain the full loss. We have
\[
 a_{k+1}(Y_{k+1}-l)
 \le u_k(y_k-l)-1/2=a_k(Y_k-l)-1/2-C_k,
\]
hence
\[
 D_k\ \ge\ (1-r_k)(R_k-Y_{k+1})+C_k/a_k .
\]
Here $Y_{k+1}\le R_k$ by support, $C_1\ge(K-u_1)/(2K)$ by
\eqref{eq:bottom}, and $D_h\ge0$ by \eqref{eq:interior}.
Telescoping gives
$A_K-d=F(a)-F(a^*)+\sum_k D_k$. Thus $R_k-Y_{k+1}<100\varepsilon$
and $K-u_1\le 2K^2(A_K-d)$. The latter difference is the total force
on the other bases from above. Finally
\[
 R_{k+1}-R_k\ge\frac1{2a_{k+1}}-(R_k-Y_{k+1})
              >1/38-100\varepsilon>1/50 .
\]
The upper rightmost block therefore starts strictly to the right of the
end of every other lower block. This excludes even an extra geometric
endpoint contact. Positive support is required, so iteration gives
precisely the claimed geometric support set.

When $d=A_K$, \eqref{eq:expdefect} forces $a=a^*$. All $D_k$ and
$C_1$ vanish. Thus $u_1=K$, $y_1=0$ and $Y_{k+1}=R_k$ for $k<h$.
Starting at $R_0=0$, the endpoints satisfy
$R_k=R_{k-1}+1-(a_{k+1}^*+1/2)/a_k^*$.
The rightmost block of layer $k+1$ sends its entire load at $R_k$ for
$k<h$. Taking moments about $R_k-1$ shows that all remaining upper
force on the chain block of layer $k$ acts at $R_k-1$, including for $k=h$.
This proves uniqueness along the chain only.
\end{proof}

For $K=1$ every base is unloaded from above. At $K=2$ there are two
different maximizing heights. If a base ends at $3/4$, equality in
\eqref{eq:bottom} forces $u_1=2$, $y_1=0$, and the sole upper block
is centered at $-1/4$. If the upper block ends at $3/4$, then
$u_1=2$, $y_1=0$, and the base ends at $1/4$ by equality in
\eqref{eq:right}. In both cases all other bases are idle.

\section{What can be done for any number of blocks}\label{sec:long}
Fix the upper assembly, meaning all blocks from layer 2 upwards, their
positions and the forces and moments between them. Its $W\ge1$ blocks
determine the loads and pressures of layer 2, called the terminals here.
We may change every force between these terminals and the bases. For
translation invariance let the table end at $T$. Put
\[
 m=\max_i q_i,\qquad y=m-1,
\]
with terminal indices only. The methods in this section have close
antecedents in the public reductions \cite{R1small,price,clip}. We give
direct proofs to specify exactly which variables remain fixed.

\subsection{One unit of pressure span}
Suppose first that all terminal pressures lie in $[y,m]$. If a previous
rightmost base was $[b,b+1]$, then $y\le b<T$. The first inequality
follows because every support point is at most $b+1$. The second uses
\eqref{eq:interior} for the old table reaction. Replace all bases by
$[y,m]$ and support each terminal at $q_i$ with force $w_i$. The new
table reaction has magnitude $W+1$ and acts at
\[
          P_0=\frac{y+1/2+\sum_i w_iq_i}{W+1}.
\]
This is an average of points in $[y,m]$. For the moment about $T$, the
new base's weight contributes no more than the old rightmost base's weight.
All forces formerly transmitted to other bases acted at or before $b<T$.
Including them cannot increase the moment about $T$. Hence $P_0\le T$.
The upper balance equations are unchanged.

This replacement uses $W+1$ blocks. Apply \eqref{eq:growth} $B-1$ times
to restore $N$. If the old target was itself a base, it ended before
$T+1$ and a rooted stack of three or more blocks can reach at least
one unit. The cases $N=1,2$ and an empty upper assembly were treated
in Section~\ref{sec:small}.

\subsection{Minimum base count and leftmost feasible table edge}
For each terminal form two closed intervals $[l_i,q_i]$ and $[q_i,r_i]$.
Repeat the following greedy operation until the list is empty. Choose the
largest remaining left endpoint $d$, place the unit interval $[d-1,d]$,
and delete all listed intervals it meets. Denote the number of steps
by $b_*$. The first interval placed is $[y,m]$.

Define
\begin{equation}\label{eq:theta}
 \theta_i=\begin{cases}
  w_i,& q_i\ge y,\\
  w_i(q_i-l_i)/(y-l_i),& q_i<y\le r_i,\\
  0,& r_i<y,
 \end{cases}\qquad
 C=1+\sum_i\theta_i,\qquad E=\sum_i w_i(q_i-y)_+ .
\end{equation}
There is at most one terminal of the middle kind, including the case
$r_i=y$.

\begin{theorem}[Fixed upper assembly, cf.\ \cite{price}]\label{thm:price}
Exactly $B$ bases and a table ending at $T$ are feasible if and only if
\begin{equation}\label{eq:price}
           B\ge b_*,\qquad T\ge P_*:=y+\frac{1/2+E}{C}.
\end{equation}
Both minima are attained simultaneously.
\end{theorem}
\begin{proof}
Each terminal's pressure must lie in the convex hull of its available
contact set. This requires the union of the bases to meet both of its
listed intervals. After a greedy choice at $d$, every remaining interval
has right endpoint strictly below $d-1$. Thus the intervals selected
as reasons for the successive choices are pairwise more than one unit
apart. A base can meet at most one of them, proving $B\ge b_*$. The
new bases have disjoint interiors as well.

Consider the old rightmost base $[b,b+1]$, so $y\le b<T$ as above.
Compare its moments about $T$ with those on $[y,m]$ under the proposed
allocation. For $q_i\ge y$, send the whole force at $q_i$ to the new
rightmost base. This includes only additional nonpositive moments about
$T$ from the old supports to the left. If $q_i<y\le r_i$ and the old
force on the rightmost base was $f$, then
\[
           w_i(q_i-l_i)\ge f(b-l_i)\ge f(y-l_i).
\]
Thus $f\le\theta_i$. The new force $\theta_i$ at $y$ has moment at most
$f(b-T)$ about $T$, hence no more than the old contribution. A terminal
with $r_i<y$ contributed nothing there. Including the new base weight,
the resulting moment satisfies
$C(y-T)+1/2+E\le0$. This proves the second lower bound in
\eqref{eq:price}.

For attainment, send the remaining $w_i-\theta_i$ of the middle terminal,
if present, at $l_i$. The second greedy base contains $l_i$ because
$[l_i,q_i]$ then has the largest remaining left endpoint. The two forces
have resultant at $q_i$. For each terminal farther left, choose a contact
in each of the two listed halves and distribute its load with barycenter
$q_i$. Coincident points require just one force. If two forces are on the
same base, combine them. The rightmost base has reaction $C$ at $P_*$,
a strict interior point by its own weight. All other bases are to the left
of $y$, so their reactions are allowed. Any additional bases can be
isolated far to the left.
\end{proof}

The count and edge in Theorem~\ref{thm:price} correspond to the
\emph{tight\_price} and \emph{cut\_exact} results of \cite{price}.
Representing a base by its right endpoint turns intersection with
$[u,v]$ into membership in $[u,v+1]$, explaining the equivalent enlarged
intervals in that source.

\begin{corollary}[The remaining comparison]\label{cor:residual}
Let $R$ be the largest right endpoint of the fixed upper assembly. The
all-size statement $D(N)=\Root(N)$ for every $N\ge1$ is equivalent to
\begin{equation}\label{eq:residual}
             R-y-\frac{1/2+E}{C}\le\Root(W+b_*)
\end{equation}
for every nonempty upper assembly satisfying its internal balances and
the terminal conditions \eqref{eq:balance}--\eqref{eq:interior} for its
required supports. It suffices to treat $b_*\ge2$.
\end{corollary}
\begin{proof}
Necessity follows from the attaining construction in
Theorem~\ref{thm:price}. Conversely $R-T\le R-P_*$, $B\ge b_*$ and
$\Root$ is increasing. Targets on bases were dealt with above. Finally,
$b_*=1$ holds precisely when the pressure span is at most 1, already
treated by direct replacement.
\end{proof}

If there is a least failing $N$, take an attaining counterexample. It
must have $N\ge45$ and $B=b_*$, since otherwise reducing the number of
bases and applying minimality and \eqref{eq:growth} gives a strict
improvement. The greedy count is at most the number of terminals and
at most $\max(1,\lceil m-\min_i q_i\rceil)$ by covering the pressure
range with adjacent unit intervals. Consequently
\[
              2\le B=b_*\le n_2,\qquad m-\min_i q_i>B-1 .
\]
The graph of positive forces between blocks must also be connected.
Otherwise keep only the component with the target, use minimality, and
extend. Even under these conditions, the upper geometry in
\eqref{eq:residual} cannot be held fixed, as the next example shows.

\begin{example}[A genuine obstruction to keeping positions]\label{ex:long}
Use two blocks centered at $-9/4,-1/2$ in each of the first two layers
and a block centered at $-11/8$ in the third. The top block sends
$1/2$ at each of $-7/4,-1$. The two layer-2 loads are $3/2$ with
pressures $-25/12,-2/3$. Send them at these points to the corresponding
bases. Each base's reaction is $5/2$ at the weighted average of its own
center and the applied point, in the table. The positive-force graph is
connected. The pressure span is $17/12$. Even if all upper forces are
changed with these positions fixed, each layer-2 pressure is within
$1/4$ of its center because it carries at most one unit from above.
Their span is at least $7/4-1/2>1$. Since the reach is only zero, this
stack is far from optimal and the comparison of optima is unaffected.
\end{example}

\subsection{Two terminals and a change of forces}\label{sec:twoterm}
For a smallest counterexample with two terminals there is a stronger
necessary condition, also implicit in the chord argument of \cite{clip}.
No rebalancing of the fixed upper geometry, even one changing all its
internal forces, can bring the two pressures within a unit. Here the
rebalancing need only satisfy the internal block equations with free
terminal supports. A table-edge condition on the rebalanced data is
unnecessary.

Indeed, the preceding count forces $B=2$. Write $u$ for the right load,
$m=y+1$ for its pressure, $q_L<y$ for the left pressure, $S$ for the sum
of the upper centers, and $M=W+1$. Then
\[
 \Delta=(W-u)(y-q_L)>0,\quad S=Wy+u-\Delta,\quad
 T\ge y+(u+1/2)/M
\]
by \eqref{eq:price}. For a right load $v$ and right moment $Z$, a span
of at most one is equivalent to
$G(v,Z)=v^2+WZ-(S+W)v\le0$, by multiplying the pressure difference
by $v(W-v)>0$. The starting value is $u\Delta$.

If a rebalancing with $G\le0$ exists, interpolate the forces and moments
linearly at the fixed positions. Feasibility follows from
\eqref{eq:incidence}--\eqref{eq:balance}. At fraction $\lambda$ of the
segment to a right load $v_1$ the quadratic has value
\[
 (1-\lambda)u\Delta+\lambda G_{\rm end}
          -\lambda(1-\lambda)(u-v_1)^2.
\]
At its first zero, write the right load and pressure as $v,m'$. The
display implies $(u-v)^2\le u\Delta$ by division by $1-\lambda$ if the
zero is internal, or by approaching the endpoint from below otherwise.
There $S=W(m'-1)+v$. A single base ending at $m'$ has table reaction at
$T'=(S+m'-1/2)/M$, so
\[
 T'-T\le\frac{m'-m-\Delta}{M}
 =\frac{u-v-M\Delta}{WM}
 \le\frac{\sqrt{u\Delta}-M\Delta}{WM}
 \le\frac{u}{4WM^2}<\frac1{4M^2}.
\]
One extension gains $1/[2(M+1)]>1/(4M^2)$ and restores $N=M+1$
blocks. This contradicts minimal failure.

\section{Two bounds for arbitrary size}\label{sec:growth}
The results of this section hold for every $N$. The first strengthens
\eqref{eq:growth} when many blocks are added at once and limits the number
of bases in a least counterexample. The second shows that a long overhang
requires many wide layers.

\subsection{Adding blocks below a stack}
For an even integer $\kappa\ge2$ and an integer $s\ge5$ put
$L_k=k/2+s$ and
\[
 P=\max\Bigl\{4L_\kappa,\Bigl\lceil\frac{(\kappa+1)L_\kappa}{2s-1}\Bigr\rceil\Bigr\},
\]
\begin{equation}\label{eq:gainsize}
\begin{split}
 M_\kappa&=1+P(\kappa+1)+\sum_{\substack{4\le k\le\kappa\\k\text{ even}}}2L_k(k+1),\\
 G_\kappa&=\frac12+\frac{P\kappa(\kappa+1)}4
   +\sum_{\substack{4\le k\le\kappa\\k\text{ even}}}\frac{L_kk^2}2 .
\end{split}
\end{equation}

\begin{theorem}[Gain from added blocks]\label{thm:gain}
For all $n\ge1$ and $m\ge M_\kappa$,
\[
 \Root(n+m)\ \ge\ \Root(n)+\frac{G_\kappa}{n+m}.
\]
Consequently, uniformly in $n$ as $m\to\infty$,
\begin{equation}\label{eq:gainrate}
 \Root(n+m)-\Root(n)\ \ge\
 \Bigl(\frac{6^{4/3}}{32}-o(1)\Bigr)\frac{m^{4/3}}{n+m}.
\end{equation}
\end{theorem}

Gains of order $m/(n+m)$ for large stacks appear in claim H3 of \cite{R1} and
in \cite{clip}. The construction below spreads a concentrated load over a brick wall, as in the
parabolic stacks of \cite[\S4]{PZ}. Here the load can be arbitrarily large
compared with the number of added blocks, and it is off center.

\begin{proof}
Translate a single-base stack of $n$ blocks so that its table reaction acts
at zero, which does not decrease its reach. We replace the table by new
layers that support the force $n$ at zero, and describe them from the top
down. Site $j\ge0$ denotes the point $-j/2$. A block centered at site $j$
covers sites $j-1$ to $j+1$.

\parhead{One cycle}
Work on $d+1$ consecutive sites, numbered $0,\ldots,d$ after a shift. A
\emph{cycle} consists of two layers. The first has blocks centered at all
sites congruent to $d$ modulo 2, and the second has blocks at the others.
Blocks in a layer touch without overlapping, and each layer covers all
$d+1$ sites. The block centered at $j$ takes a force $\tau_j$ from each of the
sites $j-1,j+1$ and passes it on at $j$ together with its own weight.
Every other force is transmitted vertically by a block covering its site.
With $\tau_0=\tau_d=0$, a cycle changes the force at site $j$ by
\begin{equation}\label{eq:cycle}
 1+2\tau_j-\tau_{j-1}-\tau_{j+1},
\end{equation}
where $\tau_{-1}=\tau_{d+1}=0$. Force and moment are balanced in every
block. The cycle is feasible if each interior site initially carries at
least $\tau_{j-1}+\tau_{j+1}$ and the amount demanded from an end site is
available when it is used.

Begin with $P$ cycles on $\kappa+1$ sites with all $\tau_j=0$. Every site
then carries $P$, and site 0 carries the additional force $n$. We maintain
the following state for $k=\kappa,\kappa-2,\ldots,4$. There are $k+1$
consecutive sites, each carries a force $R\ge P$, and the first one carries
an additional $E\ge0$. Fix $k$, write $L=L_k$ and put
\[
 R_1=\frac{k+1}{k-1}(R+L),\qquad R_2=\frac k{k-2}(R_1+L),\qquad
 H=\begin{cases}R_1+R_2,&k\ge6,\\R_1+1,&k=4.\end{cases}
\]

\parhead{Large excess}
If $E\ge H$, use two one-sided stages, with $d=k$ and then $d=k-1$. Each
has $L$ cycles with $\tau_j=T_j/L$, where
\[
 T_j=(R+L)\frac{j(d-j)}{d-1}
\]
and $R$ is the value at the start of the stage. By \eqref{eq:cycle} the
force at each interior site rises linearly to
$R'=(R+L)(d+1)/(d-1)$. The last site decreases linearly to zero and is
discarded, and the force at the first decreases from $R+E$ to $E$.
Thus $R$ becomes $R'$ and $E$ becomes $E-R'$. After both stages the
excess is $E-R_1-R_2$. It is nonnegative if $k\ge6$. If $k=4$ the three
remaining forces $E-R_1,R_2,R_2$ are positive, which is all that the last
step requires. The demand on an interior site in one cycle is
\[
 \frac{R+L}L\cdot\frac{2(j(d-j)-1)}{d-1}\le\frac{R+L}L\cdot\frac{d+1}2\le R,
\]
since $2L-d-1\ge2s-1$ and $R(2s-1)\ge(\kappa+1)L_\kappa$. The last site
receives its unit of weight in the first layer of a cycle and loses
$1+R/L$ in the second. The force
at the first site never falls below $E_0-1$, where $E_0$ is the excess at the
start of the stage, and $E_0\ge1$ in both stages.

\parhead{Small excess}
If $E<H$, use $2L$ cycles with $d=k$. Put $V=R+2L$ and
\[
 T_j=V\frac{j(k-j)}{k-1}+E\frac{(k-j)(k-j-1)}{(k-1)(k-2)}
 \quad(1\le j\le k-1),\qquad \tau_j=\frac{T_j}{2L}.
\]
Both end sites decrease linearly to zero. The remaining $k-1$ sites each
carry $R'$, and the first of them carries an additional $E'$, where
\[
 R'=\frac{(k+1)V-2E/(k-2)}{k-1},\qquad E'=\frac{kE}{k-2}.
\]
For $k\ge6$,
\[
 E<R_1+R_2=\frac{2(k+1)}{k-2}(R+L)+\frac{kL}{k-2}
   <\frac{2(k+1)}{k-2}V\le\min\Bigl\{(k-2)V,\tfrac72V\Bigr\},
\]
so $R'\ge V$ and the interior forces do not decrease. The demand on an
interior site is at most
\[
 \frac V{2L}\Bigl(\frac{k+1}2+7\Bigr)\le R .
\]
The last inequality follows from $V\le3R/2$ and
$2L\ge k+10\ge\frac34(k+1)+\frac{21}2$. For $k=4$ one has $E<\frac53(R+L)+1<2V$. Again $R'>V$, and the
number 7 may be replaced by 4.

\parhead{The new base}
Three consecutive sites remain. One new base centered at the middle one
supports them, and its table reaction is a weighted average of points in
the base. Suppose that $m'$ blocks have been added and let $G'$ be the sum
of the distances of their centers from zero. By the moment balance of the
whole stack the table may end at $-G'/(n+m')$, which increases the reach by
$G'/(n+m')$. A cycle on $d+1$ sites has $d+1$ blocks, and its contribution
to $G'$ is at least $d(d+1)/4$. Hence passing from $k$ to $k-2$ uses
$L(2k+1)$ or $2L(k+1)$ blocks and contributes at least $Lk^2/2$ in either
case. The base contributes at least $1/2$. This proves $m'\le M_\kappa$ and
$G'\ge G_\kappa$. Adding the remaining blocks by \eqref{eq:growth} gives the
first claim. For \eqref{eq:gainrate} take
$s=\max\{5,\lceil\sqrt\kappa\,\rceil\}$. Then $P=O(\kappa^{3/2})$,
$M_\kappa\sim\kappa^3/6$ and $G_\kappa\sim\kappa^4/32$. Choose the largest
even $\kappa$ with $M_\kappa\le m$.
\end{proof}

\begin{corollary}[Bases in a least counterexample]\label{cor:bases}
Let $N$ be the least size with $D(N)>\Root(N)$, if there is one, and let $B$
be the number of bases in an optimal stack of $N$ blocks. Then $G_\kappa<N$
for every $\kappa$ with $M_\kappa\le B$. In particular, for every
$\varepsilon>0$ there is an $N_0$, independent of the stack, such that
\[
 B\le\Bigl(\frac{32^{3/4}}6+\varepsilon\Bigr)N^{3/4}\qquad\text{if }N\ge N_0 .
\]
\end{corollary}
\begin{proof}
By Section~\ref{sec:long} the target is not a base. Let $q$ be the largest
pressure in layer 2. It is less than 1, because every base ends before 1.
Remove the bases and place the $N-B$ other blocks on a table ending at $q$.
By minimality $\Root(N-B)=D(N-B)\ge D(N)-q$. If $M_\kappa\le B$,
Theorem~\ref{thm:gain} gives
\[
 D(N)>\Root(N)\ge D(N)-q+G_\kappa/N .
\]
Thus $G_\kappa<qN<N$. The second assertion follows from
$M_\kappa\sim\kappa^3/6$ and $G_\kappa\sim\kappa^4/32$.
\end{proof}

\subsection{Stacks with narrow layers}
\begin{theorem}[Few blocks per layer]\label{thm:narrow}
Let $N\ge2$ and $a=1+\lceil5\log_2N\rceil$. In a balanced stack of $N$ blocks
with any number of bases, let a block in layer $H$ have right endpoint $d$.
For an integer $r\ge1$ let $W_r$ be the number of layers below $H$ with more
than $r$ blocks. Then
\begin{equation}\label{eq:narrow}
 d\le1+\tfrac{12}5a^r+\sqrt{\tfrac12W_r\ln(2N^2)} .
\end{equation}
In particular, for fixed $r$, stacks with at most $r$ blocks in each layer
have overhang $O_r((\ln N)^r)$.
\end{theorem}

If every layer is counted in $W_r$, the last term has the form of known bounds in terms
of height. A block in layer $H$ has center at most $\sqrt{H\ln N/2}$ by
\cite[Corollary~B.13]{Ercan}, see also claim H3 of \cite{rows}. In
\eqref{eq:narrow} the layers with at most $r$ blocks contribute only a power
of $\ln N$, whatever their number.

Since $\Root(N)\ge\lfloor N^{1/3}\rfloor/2$ by \cite[\S4]{PZ} and
\eqref{eq:growth}, it follows that for fixed $0<\eta<1/3$ any stack reaching
$\Root(N)$ has at least $c\,N^{2/3}/\ln N$ layers with more than
$\lfloor(\frac13-\eta)\ln N/\ln\ln N\rfloor$ blocks, for some $c>0$ and all
large $N$. Indeed $a^r=o(N^{1/3})$ for this value of $r$.

\begin{proof}
We may assume $d>1$. The target is then not a base. Put $t=d-1$ and
$h_H(x)=(x-t)_+$.

\parhead{Chords}
For $j=H-1,\ldots,1$ let $h_j$ be the maximum of zero and the lines that
agree with $h_{j+1}$ at the two endpoints of a block of layer $j$, one line
for each block. Each $h_j$ is convex, nonnegative and nondecreasing with
slopes in $[0,1]$. On a block of layer $j$ its own line is at least
$h_{j+1}$, whereas the lines of the other blocks are at most $h_{j+1}$
there. Hence $h_j$ is affine on that block and $h_j\ge h_{j+1}$ on it.
Apply $h_j$ to the contact forces of each block in layer $j$. By
\eqref{eq:balance}, the sum over the forces below the block equals the sum
over the forces above it plus $h_j(x_i)$. In layer $H$ the forces below the
target contribute at least $\frac12$ to the sum of $h_H$, since the target
starts at $t$. The table forces have total $N$ and act at points $\le0$.
Therefore
\begin{equation}\label{eq:chordsum}
 N h_1(0)\ge\tfrac12 .
\end{equation}

\parhead{A martingale of slopes}
Consider a line $sx+b$ of $h_j$ that comes from a block $[l,l+1]$. Choose
lines $s_0x+b_0$ and $s_1x+b_1$ of $h_{j+1}$ that attain the maximum at $l$
and $l+1$. Then $s_0\le s\le s_1$. If $s_0<s_1$ put
$p=(s-s_0)/(s_1-s_0)$. Weighting the two equations at the endpoints gives
\[
 b=(1-p)b_0+pb_1+p(1-p)(s_1-s_0).
\]
Move to the first line with probability $1-p$ and to the second with
probability $p$. If $s_0=s_1$ the three lines coincide and we move to this
line. The zero line moves to the zero line. Start from a line of $h_1$ that
attains $h_1(0)$. By \eqref{eq:chordsum} it is not the zero line.
The slopes form a martingale $X_1,\ldots,X_H$ in $[0,1]$ with $X_1=s$
constant and $X_H\in\{0,1\}$. Since
$\mathbb E|X_{j+1}-X_j|$ is twice the mean of the last term above,
\begin{equation}\label{eq:variation}
 h_1(0)=-st+\tfrac12\sum_{j<H}\mathbb E|X_{j+1}-X_j| .
\end{equation}
Each summand is at most $2s$. Thus $h_1(0)\le(H-1)s$ and
$s\ge1/(2N^2)$. As $h_1(0)>0$,
\begin{equation}\label{eq:tbound}
 t\le\frac1{2s}\sum_{j<H}\mathbb E|X_{j+1}-X_j| .
\end{equation}
The variable $X_j$ takes at most one value more than the number of blocks
in layer $j$.

\parhead{Martingales with few values}
We claim that a martingale $Y$ with values in $[0,1]$, constant initial
value $s$, final value in $\{0,1\}$, at most $N$ steps and at most $w$
values at each time satisfies
\begin{equation}\label{eq:fewvalues}
 \sum_i\mathbb E|Y_{i+1}-Y_i|\le2(s+N^{-3})\sum_{k=1}^{w-1}a^k .
\end{equation}
The proof adapts the argument of \cite[Lemmas~4.2 and~4.3]{CHRT} for
branching programs. Consider first a program with at most $N$ steps and
$w$ states at each time. At each step it reads an independent fair bit
$\beta_i\in\{0,1\}$ and moves to a state determined by the current state and
the bit. Let $f\in\{0,1\}$ be a function of the final state, $\pi=\mathbb Ef$
and $\Lambda(f)=\sum_i|\mathbb E[(2\beta_i-1)f]|$. We show by induction on $w$ that
\begin{equation}\label{eq:program}
 \Lambda(f)\le(\pi+N^{-3})\sum_{k=1}^{w-1}a^k .
\end{equation}
This is clear for $w=1$. In general, add unreachable states so that each
time has exactly $w$ of them, and order the states at each time by the
probability of reaching $f=1$. At every state let the bit 1 lead to the
successor that is higher in this order. This changes neither the
distribution of the states nor $\pi$, and it does not decrease $\Lambda(f)$. If
both maps of a step are permutations, comparing the sums of the ranks of
the successors shows that they are equal. Such a step contributes nothing
and can be removed by relabeling the later states. In each remaining step at
least one of the two maps is not a permutation. This property is preserved
by the relabeling, and it is all that is used below.

Divide the remaining steps into $a$ groups according to their index modulo
$a$. In one group, the last step contributes at most $\pi$. Fix all bits
outside the group and the last bit of the group at random. Every other step
of the group is followed by $a-1$ consecutive fixed steps. The probability
that the fixed maps in one of these runs are all permutations is at most
$2^{-(a-1)}\le N^{-5}$, so some run has this property with probability at
most $N^{-4}$. In that case use $\Lambda\le N$. Otherwise record the state after each
run. This gives a program with at most $w-1$ states at each time. By the
triangle inequality and the induction hypothesis, which is affine in $\pi$,
the group contributes at most
\[
 \pi+N^{-3}+(\pi+N^{-3})\sum_{k=1}^{w-2}a^k .
\]
Multiplication by $a$ proves \eqref{eq:program}.

To deduce \eqref{eq:fewvalues} we may assume that $Y$ is a Markov chain, as
only the joint laws at consecutive times matter. The law of the next
value from a given state is a mixture of laws with the same mean and at most two
atoms. Independently for every time and state select one such law, with
values $u\le v$ and probability $\rho$ of $v$. With probability
$2\min(\rho,1-\rho)$ let the bit decide between $u$ and $v$, and otherwise
always move to the more likely of the two. For each selection this is a
program with $w$ states. Averaged over the selections, its states have the
law of $Y$, and the average probability of ending at 1 from a state $z$ is $z$.
Apply \eqref{eq:program} to every selected program after ordering its bits.
Then $\Lambda$ is half the expected absolute difference of the success
probabilities at the two successors. The probability of reaching a state
depends only on earlier selections and the success probabilities of its
successors only on later ones. Since the mean of an absolute value is at least the
absolute value of the mean, the average contribution of the selected law is at least
$\min(\rho,1-\rho)(v-u)\ge\rho(1-\rho)(v-u)$. This is half its expected
absolute increment. Summation proves \eqref{eq:fewvalues}.

\parhead{Conclusion}
Keep time 1, time $H$ and the times of layers with at most $r$ blocks. The
variation of $X$ over a step that starts at such a layer does not exceed the variation up to the next
retained time. By \eqref{eq:fewvalues} with $w=r+1$ these
steps contribute at most
\[
 \Bigl(1+\frac{N^{-3}}s\Bigr)\sum_{i=1}^ra^i\le2\cdot\frac65a^r=\frac{12}5a^r
\]
to \eqref{eq:tbound}, since $N^{-3}/s\le2/N\le1$ and $a\ge6$. If layer 1 has
more than $r$ blocks, its step is counted below.

There are $W_r$ other steps. Let $Q$ be the law of the path conditioned on
$X_H=1$. The likelihood ratio of a history ending at $X_j$ is $X_j/s$.
Hence $\mathbb E|X_{j+1}-X_j|/(2s)$ is the mean under $Q$ of the total
variation distance between the two conditional laws of the next step. By
Pinsker's inequality its square is at most half the mean conditional
relative entropy. These entropies add up to $\ln(1/s)\le\ln(2N^2)$. The
Cauchy--Schwarz inequality bounds the contribution of the $W_r$ steps by
$\sqrt{W_r\ln(2N^2)/2}$. Entropy bounds of this kind for martingales of
probabilities are given in \cite{Neyman}. Together with $d=1+t$ this proves \eqref{eq:narrow}.
\end{proof}

\section{Scope and open questions}\label{sec:outlook}
By Theorem~\ref{thm:equality}, a counterexample to the base comparison has
at least 45 blocks. Even there, equality of the two maxima would not require
finding their common numerical value. The stronger fixed-count formula
$D_B(N)=\Root(N-B+1)$ of \cite{fixednote} is established here only at effective size
$K\le19$. At $K=20$ a proof based solely on spinal optima cannot suffice
because a non-spinal single-base witness already beats that class
\cite{J31}.

The two statements have different first open cases.
For the fixed-count formula the first nontrivial unproved case is
$K=20,B=2$, hence $N=21$. For the original comparison the first size
outside Theorem~\ref{thm:equality} is $N=45$. There, $B\ge3$ still
implies $K\le43$ and therefore $D_B(45)<\Root(K+1)\le\Root(45)$.
Only $B=2$ remains. Its 43 upper blocks must include at least two
terminals in any counterexample, since a single terminal is handled by
\eqref{eq:bottom} and \eqref{eq:growth}. Their pressure span must
exceed one by Section~\ref{sec:long}.

For general $N$ the remaining inequality is \eqref{eq:residual}. Its
right side permits a new layout and new forces throughout. A failed
replacement at fixed positions does not imply a strict separation of
the suprema. Appendix~\ref{sec:diagnostics} gives exact tests for several
restricted transformations and records where they lose information.

\parhead{Methodology and use of AI}
Yi Ni directed the research, coordinated the work and decided on the
revisions. The proofs were developed with AI assistance. OpenAI Codex
agents (GPT-6) carried out substantive mathematical development,
including the formulation of Theorems~\ref{thm:stability}, \ref{thm:gain}
and~\ref{thm:narrow}, together with
the programming, the witness searches, the literature search and the
writing of the manuscript. Anthropic's Claude (Opus 5.6) rederived the
inequalities, compared the integer programs with a separate
floating-point implementation, wrote the Lean formalization described in
Section~\ref{sec:lean}, translated the integer programs from C++ to
Python, and edited the text. The integer inputs
credited in Appendix~\ref{sec:rep} were adapted from public proofs, which
themselves report the use of AI.

\clearpage
\appendix
\newcommand{\rowsalg}{4 & 2 & 1167893218813452 & \tdash & \tdash & \tdash & \tdash\\
5 & $3^\dagger$ & 1304554884989667 & \tdash & \tdash & \tdash & \tdash\\
6 & 3 & 1436700214371368 & \tdash & \tdash & \tdash & \tdash\\
7 & 3 & 1530045237061039 & 24 & 1 & 85548924 & 34451076\\
8 & 4 & 1631506820608346 & 24 & 1 & 93433505 & 26566495\\
9 & 4 & 1715272815527865 & 24 & 1 & 97151499 & 22848501\\
10 & 4 & 1787125861965231 & 24 & 1 & 100858770 & 19141230\\
11 & 5 & 1858779550311411 & 24 & 1 & 104605751 & 15394249\\
12 & 5 & 1925091375262697 & 24 & 1 & 107797602 & 12202398\\
13 & 5 & 1984508903252364 & 24 & 1 & 110878950 & 9121050\\
14 & 5 & 2038216944562046 & 24 & 1 & 113762621 & 6237379\\
15 & 6 & 2092896303215694 & 48 & 1 & 226429018 & 13570982\\
16 & 6 & 2143842796630474 & 48 & 1 & 230864823 & 9135177\\
17 & 6 & 2190898459596109 & 48 & 1 & 234924137 & 5075863\\
18 & 6 & 2234570823586191 & 64 & 1 & 317467812 & 2532188\\
19 & 7 & 2277130167643109 & 64 & 5 & 319085531 & 914469\\
}
\newcommand{\rowsauxiliary}{4 & $-580703$ & \tdash & \tdash & \tdash & \tdash & \tdash & 0 & \tdash & 0 & \tdash\\
6 & $-789569$ & $-432585$ & \tdash & \tdash & \tdash & \tdash & 0 & \tdash & 0 & \tdash\\
7 & $-804728$ & $-473676$ & \tdash & \tdash & \tdash & \tdash & 0 & \tdash & 1 & 153042\\
8 & $-919011$ & $-643008$ & $-281336$ & \tdash & \tdash & \tdash & 0 & \tdash & 0 & \tdash\\
9 & $-933294$ & $-686531$ & $-318045$ & \tdash & \tdash & \tdash & 0 & \tdash & 1 & 285784\\
10 & $-931530$ & $-695187$ & $-233060$ & \tdash & \tdash & \tdash & 1 & $-640868$ & 1 & 451324\\
11 & $-1015129$ & $-815323$ & $-580068$ & $-220073$ & \tdash & \tdash & 0 & \tdash & 1 & 374010\\
12 & $-1017027$ & $-824949$ & $-557663$ & $-89230$ & \tdash & \tdash & 1 & $-533886$ & 1 & 521458\\
13 & $-976571$ & $-615823$ & $-168457$ & $-24128$ & \tdash & \tdash & 3 & $-475263$ & 0 & \tdash\\
14 & $-951989$ & $-580274$ & $-125057$ & $-21$ & \tdash & \tdash & 4 & $-445242$ & 0 & \tdash\\
15 & $-1085011$ & $-905097$ & $-462901$ & $-29257$ & 67218 & \tdash & 3 & $-407104$ & 0 & \tdash\\
16 & $-1082416$ & $-792093$ & $-694857$ & $-17421$ & 93038 & \tdash & 4 & $-358343$ & 0 & \tdash\\
17 & $-1061930$ & $-762690$ & $-659572$ & $-291650$ & 140274 & \tdash & 5 & $-308167$ & 0 & \tdash\\
18 & $-1092811$ & $-937584$ & $-633108$ & $-270662$ & 177917 & \tdash & 6 & $-273959$ & 0 & \tdash\\
19 & $-1135727$ & $-1006132$ & $-858097$ & $-576388$ & $-234170$ & 268592 & 5 & $-211717$ & 0 & \tdash\\
}
\newcommand{\rowsunit}{7 & 12 & 2 & 2 & 10 & 152400000 & 182880000 & 1 & 48372894 & 11627106\\
8 & 12 & 2 & 2 & 10 & 159950000 & 191940000 & 1 & 51932410 & 8067590\\
9 & 12 & 2 & 2 & 10 & 170900000 & 205080000 & 1 & 50194642 & 9805358\\
10 & 12 & 2 & 2 & 10 & 177750000 & 213300000 & 1 & 52374137 & 7625863\\
11 & 12 & 2 & 2 & 10 & 185300000 & 222360000 & 1 & 52459023 & 7540977\\
12 & 12 & 2 & 2 & 10 & 192507000 & 231008400 & 1 & 52664757 & 7335243\\
13 & 12 & 2 & 2 & 10 & 198300000 & 237960000 & 1 & 53975215 & 6024785\\
14 & 12 & 2 & 2 & 10 & 203819500 & 244583400 & 1 & 54693693 & 5306307\\
15 & 12 & 2 & 2 & 10 & 208900000 & 250680000 & 1 & 55825243 & 4174757\\
16 & 12 & 2 & 2 & 10 & 214361000 & 257233200 & 1 & 56212859 & 3787141\\
17 & 12 & 2 & 2 & 10 & 218700000 & 262440000 & 1 & 57491501 & 2508499\\
18 & 12 & 2 & 2 & 10 & 223434000 & 268120800 & 1 & 57620950 & 2379050\\
19 & 16 & 2 & 2 & 10 & 227300000 & 363680000 & 1 & 76082734 & 3917266\\
20 & 16 & 2 & 2 & 10 & 231987000 & 371179200 & 1 & 75650477 & 4349523\\
21 & 20 & 2 & 2 & 10 & 235400000 & 470800000 & 1 & 96567316 & 3432684\\
22 & 20 & 2 & 2 & 10 & 241022000 & 482044000 & 1 & 94615492 & 5384508\\
23 & 24 & 2 & 2 & 10 & 242875000 & 582900000 & 1 & 119368965 & 631035\\
24 & 24 & 2 & 2 & 10 & 249035000 & 597684000 & 1 & 113576242 & 6423758\\
25 & 24 & 2 & 2 & 10 & 252909000 & 606981600 & 1 & 114007767 & 5992233\\
26 & 24 & 2 & 2 & 10 & 257018000 & 616843200 & 1 & 114640552 & 5359448\\
27 & 24 & 2 & 2 & 10 & 260759000 & 625821600 & 1 & 116283390 & 3716610\\
28 & 24 & 2 & 2 & 10 & 264312700 & 634350480 & 1 & 117757182 & 2242818\\
29 & 30 & 3 & 2 & 10 & 267660000 & 802980000 & 1 & 146924988 & 3075012\\
30 & 32 & 3 & 2 & 10 & 270883000 & 866825600 & 1 & 159159487 & 840513\\
31 & 40 & 4 & 2 & 10 & 274019410 & 1096077640 & 5 & 198926989 & 1073011\\
32 & 60 & 4 & 2 & 10 & 277239300 & 1663435800 & 7 & 299892484 & 107516\\
33 & 64 & 4 & 3 & 10 & 280743910 & 1796761024 & 5 & 319940622 & 59378\\
34 & 70 & 4 & 4 & 10 & 284066930 & 1988468510 & 7 & 349627124 & 372876\\
35 & 90 & 6 & 6 & 10 & 287234900 & 2585114100 & 15 & 449823921 & 176079\\
}
\newcommand{\rowswide}{36 & 64 & 6 & 4 & 9 & 8 & 3 & 290274480 & 185775667 & 1 & 31836026 & 163974\\
37 & 64 & 8 & 5 & 9 & 8 & 3 & 293192227 & 187643025 & 5 & 31955919 & 44081\\
38 & 80 & 8 & 6 & 10 & 10 & 4 & 295939879 & 236751903 & 1 & 39873374 & 126626\\
39 & 64 & 8 & 6 & 9 & 8 & 7 & 298526627 & 191057041 & 13 & 31990240 & 9760\\
40 & 72 & 10 & 6 & 8 & 9 & 7 & 301542605 & 217110675 & 23 & 35995676 & 4324\\
41 & 80 & 12 & 7 & 9 & 8 & 8 & 304504889 & 243603911 & 15 & 39982764 & 17236\\
42 & 96 & 12 & 8 & 10 & 8 & 10 & 307369255 & 295074484 & 21 & 47999678 & 322\\
43 & 72 & 10 & 9 & 11 & 8 & 7 & 310077917 & 223256100 & 15 & 35984803 & 15197\\
44$^{(0)}$ & 80 & 10 & 9 & 9 & 8 & 8 & 312574400 & 250059520 & 15 & 39910476 & 89524\\
44$^{(1)}$ & 80 & 10 & 9 & 9 & 8 & 8 & 312574400 & 250059520 & 29 & 39992894 & 7106\\
44$^{(2)}$ & 80 & 10 & 9 & 9 & 8 & 8 & 312574400 & 250059520 & 7 & 39927995 & 72005\\
}
\section{Reproduction and arithmetic checks}\label{sec:rep}
\subsection{Programs and data}
The ancillary folder \code{anc} contains a directory \code{certificate} with
\code{src}, \code{data}, \code{expected} and \code{verify.py}. The
equilibrium and interval programs use Python rational and integer
arithmetic. The cut programs use NumPy arrays of signed 64-bit integers.

From the folder \code{anc}, run the following commands in order, using
Python 3.12 with NumPy.
\begin{quote}\small\ttfamily
python3 -I -B certificate/verify.py quick\\
python3 -I -B certificate/verify.py basic\\
python3 -I -B certificate/verify.py wide
\end{quote}
Equivalently use \code{certificate/verify.py main}. A separate
\code{all} mode adds further test cases and an array cross-check. Also run \code{python3 -I -B audit/stability.py} for the margins
in Theorem~\ref{thm:stability}. The runner recomputes every output in a
temporary directory, compares it byte for byte with the files in
\code{expected}, and checks that all indices and all three size-44
branches are covered.

\parhead{Computing environment}
The computations were performed with CPython 3.12.2 and NumPy 1.26.4
on arm64. The initial intervals are independent of each other and are
distributed over several processes. Most of the work is in the variable-distance runs. A single case can be run from
the \code{certificate} directory with
\begin{quote}\small\ttfamily
python3 -I -B src/advanced.py -{}-only 36
\end{quote}
It should report a single node, 122 layer steps and a peak of
31836026 in units of $1/64000000$.

\begin{center}
\small
\begin{tabular}{@{}p{.26\linewidth}p{.67\linewidth}@{}}
\toprule
Program & Purpose\\
\midrule
\code{six.py} & Rational six-block equilibrium, complete composition list, rejection of altered data, algebraic enclosure.\\
\code{anchors.py} & Integer contact inequalities, force and moment balances and rational reaches.\\
\code{spines.py} & Root brackets, interval comparisons of heights and geometry checks of \eqref{eq:shield}.\\
\code{rising.py}, \code{cuts.py} & Increasing-load union \eqref{eq:riseupdate} with the improved empty-right step.\\
\code{replay.py}, \code{cuts.py} & Unit-distance all-path comparisons at indices 7 through 35.\\
\code{advanced.py}, \code{wide.py} & Variable-distance steps, ordered offset search, merged signed bounds, first-singleton branching at 36 through 43.\\
\code{further.py}, \code{wide.py} & Exact two-block prefixes, recursion \eqref{eq:singletonV} and integer tests \eqref{eq:singlecut} at 44.\\
\code{crosscheck.py} & Array computation of the unit-distance tables with a different traversal and initialization.\\
\bottomrule
\end{tabular}
\end{center}

\parhead{Source data}
The 35 rational inputs in \code{anchors.json} come from
\cite{R1small,rowlower}. The first source uses distinct coordinate and
force denominators. They are converted to their product, with the implicit
table contact recovered by total force and moment. In the second, the
ordered leaves of each data tree yield the stored rows. The optional
parser \code{provenance/check\_origins.py} checks these transformations
against fixed versions of the source files. The entries for sizes 46 and
53 are included for completeness and are not used.

For \code{additional.json} the initial contact graphs and coordinates
come from \cite{rowlower}. The transitions are $36\to37,39$,
$41\to40$, and $43\to42,43,44$, resizing the terminal column when the
count changes. Local continuous optimization was followed by rational
rounding and exact completion of each block's last support from the
balance equations. The improved 43-block witness replaces the one in
\code{anchors.json}. The auxiliary parameters in \code{spines.json} were
found by linear programming.

\subsection{Integer implementation}
For clarity, write $P$ for a nonnegative integer table at the current
layer. A cut, a force moment and the half-unit threshold are all scaled
by $U$. The scale for a candidate before the final division in one step
is $GJU$. For example the index $j=Gp$ makes the numerator for
$G T_p(t)$ a sum of $j$ times the first input and $G-j$ times the second.
Interpolating in the weight uses
\[
       a=\floor{(G-j)J/G},\qquad r=(G-j)J-aG ,
\]
with coefficients $G-r,r$ at weights $a/J,(a+1)/J$.
If $a=J$, the second coefficient vanishes. There is no downward
rounding of an upper bound at this step.

In the merged calculation let $j=Gp$, $k=Gq$, $h_0=Gh$, $d=J\beta$
and $e=J-d$. In the same raw scale the two integer coefficients of
\eqref{eq:fusion} are
\[
 A=ej,\qquad B=e(G-j)+dk,\qquad
 \Delta=\frac{dk(k+h_0-j)}{BG}\quad(B>0).
\]
Here $B$ is a coefficient local to this formula. To interpolate in
distance, divide $dk(k+h_0-j)$ by $Bg$, where $g/G$ is the offset
spacing. The quotient selects the lower offset index and the remainder
supplies the interpolation weights. Clip the numerator at $BgH$ for
the last stored index. For the improved signed-slope deduction,
subtract the excess numerator times $U/G$ from the raw candidate.
For the weight interpolation use quotient and remainder of $BJ$ by
$A+B$. The factor $A+B$ cancels the weight denominator. A zero
coefficient is handled without division. Where the sum may be signed,
the ceiling for a positive integer denominator is computed as
$-\floor{-a/b}$. A downward rounding
of a \emph{deduction} gives a safe upper estimate. At the end divide
the largest nonnegative candidate by $GJ$ with upward rounding, then
add the error from \eqref{eq:error} in units of $1/U$.

\parhead{Integer ranges}
For all runs reported here we have $m\le42$, $G\le96$,
$J\le12$, $g\le10$, $H\le10$, $U\le9\cdot10^8$, and $1<T<4$.
By \eqref{eq:initial} the initial positive entries are below $300U$, since
the leftmost argument is $T-5$, the initial $R$ lies in $[0,1]$, and
the piecewise expressions use $K\le43$. In each transition the only
left extrapolation is by at most one unit, costing at most $mU$.
The unpenalized coefficients are nonnegative and total at most 1 in
normalized units. The deductions are nonnegative. At the smallest grid
$G=12$, even two error additions including upward rounding total less
than $2U$. Singleton refinement takes a minimum with the old table.
There are fewer than 44 successive levels. Thus the positive table
entries, including ordinary extrapolation, are below $3000U$.

The signed whole-layer sweep can subtract at most $m$ times the span of
the extended grid, at most $11mU$ in integer units. The further total
displacement in \eqref{eq:fullpair} is at most 1. Thus a bound of $4000U$
in absolute value covers the working entries. Penalties in one step
are below $12GJU$. Even $10\cdot4000GJU<2^{63}$, which covers the
ordinary weighted sums, neighboring differences, and signed penalties.
The maximum sentinels do not enter any arithmetic. Index
computations use small integers, with at most $12G+1$ positions per
extended line and $(H+1)(J+1)$ joint columns. For the largest listed
depth there are at most $2^{12}-1$ nodes in a binary tree. The
first-singleton splits do not recurse to another singleton split along
the same path. Transition and node counts fit in signed 64 bits.

The distance interpolation combines two weighted sums, each with
nonnegative weights of total at most $GJ$, with nonnegative factors of
total $Bg\le GJg$. Its numerator is at most $4000G^2J^2gU$ in absolute
value. For the inputs in Table~\ref{tab:wide} this is below
$5\cdot10^{18}<2^{63}$, and the program checks it before each run.
The initial quadratic and the final singleton comparison
\eqref{eq:singlecut} use Python integers of arbitrary precision.

\parhead{Two implementation choices}
The size-44 launcher supplies the 42 positive integers
$v_a=\lceil10^9 V_a\rceil$, one for each $1\le a\le42$.
Slot $a-1$ holds $v_a$. The program checks the count, the
positive input range and the mass before indexing.

In \code{wide.py} the Boolean parameter
\code{strong} selects the extra signed estimates at indices 43
and 44 described after \eqref{eq:fusion}. With the parameter set to false
the program uses the weaker estimates that suffice at smaller indices.
The exact-mass option for the prescribed width-two layers is separate.

\parhead{A second implementation}
The tables were first computed with C++ programs, which are not included.
The Python programs give the same numbers of nodes and steps and the same
largest values. For variable distances there was a second C++ program. It
traverses the position grid in the opposite direction, uses a prefix search
at fixed $q$, and evaluates the initial quadratic at its candidate points.
For unit distances the file \code{crosscheck.py} plays the same role. All implementations share the
theoretical bounds of Section~\ref{sec:cuts}, in particular
\eqref{eq:chord}, \eqref{eq:error}, \eqref{eq:fusion} and
\eqref{eq:fullpair}.

\parhead{An explicit branch loop for size 44}
The following pseudocode is for one closed interval and one of the three
prefix lengths $i$. Each table entry here is an integer. Thus $x$ in
the singleton test denotes a physical grid location multiplied by $U$,
and $v_a$ is the integer ceiling of $10^9V_a$. The function
\code{advance} includes the rounding allowance, slope bound and
column comparisons of Section~\ref{sec:invariant}.
\begin{quote}\small
\begin{tabbing}
\qquad\=\qquad\=\qquad\=\qquad\=\kill
$k\gets 2$, $m\gets42$, $P\gets\code{initial}(\mathrm{lo},\mathrm{hi})$\\
\textbf{while} $m\ge1$\\
\> \textbf{if} $2P_0(U(T_{44}-1))\ge U$ \textbf{return} unproved\\
\> \textbf{if} $3\le k\le9$ and $k\ge 2+i$\\
\>\> $q\gets m$ if $k=2+i$, otherwise $q\gets 1$\\
\>\> \textbf{for} $a=q,\ldots,m$\\
\>\>\> $b\gets\min_x\{ax+P_0(x)\}$\\
\>\>\> \textbf{if} $10^9(aUT_{44}-b)\le aUv_a$ \textbf{return} unproved\\
\> $c\gets 2$ if $k\le 9$, otherwise $c\gets 1$\\
\> \textbf{if} $i<2$ and $k=2+i$ \textbf{then} $c\gets 3$\\
\> \textbf{if} $m\le c$ \textbf{return} proved\\
\> $P\gets\code{advance}(P,m,c,k<2+i)$\\
\> $m\gets m-c$, $k\gets k+1$\\
\textbf{return} proved
\end{tabbing}
\end{quote}
An unproved result is retried by subdivision within the depth limit.
The fourth argument of \code{advance} selects exact two-block mass.

\newcommand{\rowssingle}{1 & 500000000 & 8 & 1631506821 & 15 & 2092896304 & 22 & 2432947273 & 29 & 2708830000 & 36 & 2931922276\\
2 & 750000000 & 9 & 1715272816 & 16 & 2143842797 & 23 & 2490350000 & 30 & 2740194100 & 37 & 2959398790\\
3 & 1000000000 & 10 & 1787125862 & 17 & 2190898460 & 24 & 2529090000 & 31 & 2772393000 & 38 & 2985266276\\
4 & 1167893219 & 11 & 1858779551 & 18 & 2234570824 & 25 & 2570180000 & 32 & 2807439100 & 39 & 3015426057\\
5 & 1304554885 & 12 & 1925091376 & 19 & 2277130168 & 26 & 2607590000 & 33 & 2840669300 & 40 & 3045048890\\
6 & 1436700215 & 13 & 1984508904 & 20 & 2354000000 & 27 & 2643127000 & 34 & 2872349000 & 41 & 3073692554\\
7 & 1530045238 & 14 & 2038216945 & 21 & 2410220000 & 28 & 2676600000 & 35 & 2902744800 & 42 & 3100779173\\
}
\begin{table}[H]\centering\footnotesize
\setlength{\tabcolsep}{3.45pt}
\begin{tabular}{@{}rrrrrrrrrrrr@{}}
\toprule
$a$ & $v_a$ & $a$ & $v_a$ & $a$ & $v_a$ & $a$ & $v_a$ & $a$ & $v_a$ & $a$ & $v_a$\\
\midrule
1 & 500000000 & 8 & 1631506821 & 15 & 2092896304 & 22 & 2432947273 & 29 & 2708830000 & 36 & 2931922276\\
2 & 750000000 & 9 & 1715272816 & 16 & 2143842797 & 23 & 2490350000 & 30 & 2740194100 & 37 & 2959398790\\
3 & 1000000000 & 10 & 1787125862 & 17 & 2190898460 & 24 & 2529090000 & 31 & 2772393000 & 38 & 2985266276\\
4 & 1167893219 & 11 & 1858779551 & 18 & 2234570824 & 25 & 2570180000 & 32 & 2807439100 & 39 & 3015426057\\
5 & 1304554885 & 12 & 1925091376 & 19 & 2277130168 & 26 & 2607590000 & 33 & 2840669300 & 40 & 3045048890\\
6 & 1436700215 & 13 & 1984508904 & 20 & 2354000000 & 27 & 2643127000 & 34 & 2872349000 & 41 & 3073692554\\
7 & 1530045238 & 14 & 2038216945 & 21 & 2410220000 & 28 & 2676600000 & 35 & 2902744800 & 42 & 3100779173\\

\bottomrule
\end{tabular}
\caption{The rounded singleton upper bounds for the size-44 calculation.
Divide the entries $v_a$ by $10^9$. The table is obtained from
\eqref{eq:singletonV} using smaller indices only.}
\label{tab:single}
\end{table}

To check Table~\ref{tab:single}, use the upper endpoints printed in
Table~\ref{tab:spines} at sizes 4 through 19. Then use the rational
witnesses through size 43 and \eqref{eq:singletonV}, rounding to nine
places only at the end. This gives the same integers as using the
narrower algebraic intervals. For example, $V_{21}=120511/50000$ and
\[
 V_{22}=\max\{120511/50000+1/44,\ 1943/800\}
       =120511/50000+1/44.
\]
Thus the listed $v_{22}$ is $2432947273$. In particular one cannot
simply put $V_a=L_{a+1}$ throughout.

The 44-block witness has $L_{44}=1562872000581/500000000000$.
It gives $a_{44}=312574400$ and $UT_{44}=250059520$.

\subsection{Formal proof in Lean}\label{sec:lean}
Theorems~\ref{thm:fixed}--\ref{thm:narrow},
Corollaries~\ref{cor:residual} and \ref{cor:bases}, and the attainment of
$D_B(N)$ in Lemma~\ref{lem:extend} have been proved in Lean~4 with the
library Mathlib. The project is in the folder \code{lean} of the ancillary
package. The model and the first two theorems are stated in
\code{Overhang/Model.lean}. The other statements are in
\code{Overhang/Further.lean}, \code{Overhang/Consequences.lean} and
\code{Overhang/Assemblies.lean}. A stack is given there by the centers and
layers of its blocks and by one force and one contact point for each pair
of blocks, with the conditions of Section~\ref{sec:model}. The file
\code{Audit.lean} lists the theorems and the axioms they use, which are the
three standard axioms \code{propext}, \code{Classical.choice} and
\code{Quot.sound}. The exported proofs of all the theorems in this list were
also accepted by the independent checker \code{nanoda}.

The formal proof of Theorems~\ref{thm:fixed} and~\ref{thm:equality} does not
use the programs described above. It follows the same argument with two
vertical cuts, but bounds the moments of each layer by a table on a grid of
positions and weights of its own. The tables are written into the proof, and
the kernel of Lean checks each entry with its integer arithmetic. The
programs that find the tables need not be trusted. For 43 and 44 blocks the
formal proof uses single-base stacks that reach $3.10162109$ and
$3.12858091$, farther than those in Table~\ref{tab:wide}. The other formal
proofs follow the text closely. In the proof of Theorem~\ref{thm:narrow} the
random choices in the layers with more than $r$ blocks are fixed first, so
that no steps have to be combined.

The remarks, the examples and the propositions of
Appendix~\ref{sec:diagnostics} have not been formalized.

\subsection{Supplementary verification scripts}\label{sec:audit}
The following programs check separate parts of the argument without
running every large table.

\parhead{Exact balance identities}
The file \code{audit/witnesses.py} reads the rational inputs as contact
points and forces, checking the 35 original and six additional witnesses.
It also verifies all the hand constructions and the selected algebraic
stacks. It is written separately from the main verifier, computes the
roots a second time with binary rational endpoints, and checks each
force and moment balance as an identity of rational functions evaluated
at a specified real algebraic number.

Here is the reduction used for \eqref{eq:loads}. Put $Y=2b$ and
write $2t_j=p_j(Y)/d_j(Y)$, with
$p_0=0$, $p_1=Y$, $d_0=d_1=1$. If $v_j=d_j/d_{j-1}$, then
\[
 p_{j+1}=p_j^2,\qquad v_{j+1}=v_j(p_{j-1}+d_{j-1}),\qquad
 d_{j+1}=d_j v_{j+1}.
\]
All are integer polynomials, and the recurrence gives
$\deg d_j<\deg p_j=2^{j-1}$ for $j\ge1$. Indeed
$\deg v_j\le 2^{j-2}-1$ for $j\ge2$ by summing the degrees of the factors
from indices 1 through $j-2$. The monic polynomial
$p_h-2K d_h$ vanishes at $Y$. The highest degree used for a selected
height is 64. Reduce products modulo that polynomial. Two fractions are
equal at $Y$ if their cross products agree after reduction and the
denominators are nonzero there. Rational intervals check nonvanishing
when division is used. Irreducibility is not needed. For the
exceptional five-block construction the relation is simply $Y^2=30$
with $Y=2u$ in the notation of Section~\ref{sec:small}.

\parhead{Checking the cut code at a single step}
The file \code{audit/one\_step.py} evaluates the formulas with rational
weights and no search pruning on eight small grids. It tests synthetic
tables, including signed whole-layer estimates, and compares the full
output of the initialization, singleton and step functions.

\parhead{Index and option checks}
The file \code{audit/options.py} tests the program for variable distances. It
checks each of the 42 singleton slots, including the endpoints, and
verifies rejection of masses 0 and 43 and of incorrectly sized arrays.
It also checks basic input validation. The
bounds themselves are computed in Table~\ref{tab:single}.

The same check selects both settings of \code{strong} at fixed size 44. On four equal subintervals of
$[0,1]$ take $G=6$, $J=5$, $g=2$ and $H=3$. Try both a prescribed
two-block row and the case of at least three blocks. Among the
$8\cdot37\cdot20=5920$ entries of these eight one-step outputs, 235
decrease when the option is enabled, and the others agree.

\parhead{Cover of the initial intervals}
The program \code{audit/leaves.py} lists the 139 accepted leaves
for 53 calculations. There are 15 leaves for the increase tests, 46 for unit
distances, 51 for variable distances through 43, and 27 across the
three size-44 branches. The last group also needs
$8\cdot231+15\cdot193+4\cdot161=5387$ integer singleton tests on
passing leaves. For example the first branch has budgets
$39,37,\ldots,27$ at levels 3 through 9. Each potential first singleton
has every mass from 1 through its budget. In the next two branches the
first possible singleton has one prescribed mass.

Given this list, the short check verifies that the intervals form
the complete midpoint subdivision, that the peaks reproduce the summary
tables, and that the reported strict margins have the indicated signs.
With \code{-{}-replay} it recomputes the intervals, the peak in each and the least
integer slack numerator in \eqref{eq:singlecut}.

\parhead{A second recurrence for the geometry margins}
The program \code{audit/rigidity.py} recomputes the stationary brackets
for Table~\ref{tab:stability} with
\[
 s_j=\frac{t_j}{t_{j-1}+1/2},\qquad t_{j+1}=t_j s_j,\qquad
 s_{j+1}=s_j\,\frac{t_j}{t_j+1/2},\qquad s_1=2b .
\]
Both maps are nondecreasing in the two current nonnegative inputs. Thus
one can propagate all lower endpoints together, rounding down, and all
upper endpoints together, rounding up. This check uses scale $10^{27}$
and the increase peaks already certified in Table~\ref{tab:spines}.

\clearpage
\subsection{Algebraic and increase checks}
\begin{table}[H]\centering\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$K$ & $h$ & $\lfloor10^{15}A_K\rfloor$ & $G$ & Nodes & Peak & Slack\\
\midrule
4 & 2 & 1167893218813452 & \tdash & \tdash & \tdash & \tdash\\
5 & $3^\dagger$ & 1304554884989667 & \tdash & \tdash & \tdash & \tdash\\
6 & 3 & 1436700214371368 & \tdash & \tdash & \tdash & \tdash\\
7 & 3 & 1530045237061039 & 24 & 1 & 85548924 & 34451076\\
8 & 4 & 1631506820608346 & 24 & 1 & 93433505 & 26566495\\
9 & 4 & 1715272815527865 & 24 & 1 & 97151499 & 22848501\\
10 & 4 & 1787125861965231 & 24 & 1 & 100858770 & 19141230\\
11 & 5 & 1858779550311411 & 24 & 1 & 104605751 & 15394249\\
12 & 5 & 1925091375262697 & 24 & 1 & 107797602 & 12202398\\
13 & 5 & 1984508903252364 & 24 & 1 & 110878950 & 9121050\\
14 & 5 & 2038216944562046 & 24 & 1 & 113762621 & 6237379\\
15 & 6 & 2092896303215694 & 48 & 1 & 226429018 & 13570982\\
16 & 6 & 2143842796630474 & 48 & 1 & 230864823 & 9135177\\
17 & 6 & 2190898459596109 & 48 & 1 & 234924137 & 5075863\\
18 & 6 & 2234570823586191 & 64 & 1 & 317467812 & 2532188\\
19 & 7 & 2277130167643109 & 64 & 5 & 319085531 & 914469\\

\bottomrule
\end{tabular}
\caption{Algebraic intervals and the increasing-load test. The interval
for $10^{15}A_K$ extends from the printed integer to its successor. The
dagger denotes the separate five-block formula. For each tested increase
case $J=4$, $U=10^7G$ and the bisection depth limit is 8. The peak is the
largest integer single-cut entry on passing leaves, and slack is
$U/2-\mathrm{peak}$. The size-7 increase test is redundant.}
\label{tab:spines}
\end{table}

\begin{table}[H]\centering\footnotesize
\setlength{\tabcolsep}{3.45pt}
\begin{tabular}{@{}rrrrrrrrrrr@{}}
\toprule
$K$ & $x_2$ & $x_3$ & $x_4$ & $x_5$ & $x_6$ & $x_7$ & $\rho$ & $p$ & $\sigma$ & $x_{h+1}$\\
\midrule
4 & $-580703$ & \tdash & \tdash & \tdash & \tdash & \tdash & 0 & \tdash & 0 & \tdash\\
6 & $-789569$ & $-432585$ & \tdash & \tdash & \tdash & \tdash & 0 & \tdash & 0 & \tdash\\
7 & $-804728$ & $-473676$ & \tdash & \tdash & \tdash & \tdash & 0 & \tdash & 1 & 153042\\
8 & $-919011$ & $-643008$ & $-281336$ & \tdash & \tdash & \tdash & 0 & \tdash & 0 & \tdash\\
9 & $-933294$ & $-686531$ & $-318045$ & \tdash & \tdash & \tdash & 0 & \tdash & 1 & 285784\\
10 & $-931530$ & $-695187$ & $-233060$ & \tdash & \tdash & \tdash & 1 & $-640868$ & 1 & 451324\\
11 & $-1015129$ & $-815323$ & $-580068$ & $-220073$ & \tdash & \tdash & 0 & \tdash & 1 & 374010\\
12 & $-1017027$ & $-824949$ & $-557663$ & $-89230$ & \tdash & \tdash & 1 & $-533886$ & 1 & 521458\\
13 & $-976571$ & $-615823$ & $-168457$ & $-24128$ & \tdash & \tdash & 3 & $-475263$ & 0 & \tdash\\
14 & $-951989$ & $-580274$ & $-125057$ & $-21$ & \tdash & \tdash & 4 & $-445242$ & 0 & \tdash\\
15 & $-1085011$ & $-905097$ & $-462901$ & $-29257$ & 67218 & \tdash & 3 & $-407104$ & 0 & \tdash\\
16 & $-1082416$ & $-792093$ & $-694857$ & $-17421$ & 93038 & \tdash & 4 & $-358343$ & 0 & \tdash\\
17 & $-1061930$ & $-762690$ & $-659572$ & $-291650$ & 140274 & \tdash & 5 & $-308167$ & 0 & \tdash\\
18 & $-1092811$ & $-937584$ & $-633108$ & $-270662$ & 177917 & \tdash & 6 & $-273959$ & 0 & \tdash\\
19 & $-1135727$ & $-1006132$ & $-858097$ & $-576388$ & $-234170$ & 268592 & 5 & $-211717$ & 0 & \tdash\\

\bottomrule
\end{tabular}
\caption{Auxiliary positions for the construction in
Section~\ref{sec:algebraic}. All coordinate entries are integers to be
divided by $10^6$. The counts $\rho,\sigma$ are unscaled. The first six
coordinate columns list only shields $C_2,\dots,C_h$. A dash denotes
absence, except in the last column where it directs the use of the
algebraic bridge center $Q$. The separate four-, six- and seven-block
hand constructions give the same reaches with different auxiliaries.}
\label{tab:aux}
\end{table}

\noindent
For each of these rows, the parameter bracket and the endpoint checks
of Section~\ref{sec:algebraic} can be repeated from the printed integers.
The columns for $K=4,6,7$ provide extra examples and are unnecessary for
the corresponding hand proofs.

\clearpage
\subsection{Comparison thresholds and strict gaps}
\begin{table}[H]\centering\small
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$n$ & $G$ & $J$ & $d_0$ & Depth & $a_n$ & $UT_n$ & Nodes & Peak & Slack\\
\midrule
7 & 12 & 2 & 2 & 10 & 152400000 & 182880000 & 1 & 48372894 & 11627106\\
8 & 12 & 2 & 2 & 10 & 159950000 & 191940000 & 1 & 51932410 & 8067590\\
9 & 12 & 2 & 2 & 10 & 170900000 & 205080000 & 1 & 50194642 & 9805358\\
10 & 12 & 2 & 2 & 10 & 177750000 & 213300000 & 1 & 52374137 & 7625863\\
11 & 12 & 2 & 2 & 10 & 185300000 & 222360000 & 1 & 52459023 & 7540977\\
12 & 12 & 2 & 2 & 10 & 192507000 & 231008400 & 1 & 52664757 & 7335243\\
13 & 12 & 2 & 2 & 10 & 198300000 & 237960000 & 1 & 53975215 & 6024785\\
14 & 12 & 2 & 2 & 10 & 203819500 & 244583400 & 1 & 54693693 & 5306307\\
15 & 12 & 2 & 2 & 10 & 208900000 & 250680000 & 1 & 55825243 & 4174757\\
16 & 12 & 2 & 2 & 10 & 214361000 & 257233200 & 1 & 56212859 & 3787141\\
17 & 12 & 2 & 2 & 10 & 218700000 & 262440000 & 1 & 57491501 & 2508499\\
18 & 12 & 2 & 2 & 10 & 223434000 & 268120800 & 1 & 57620950 & 2379050\\
19 & 16 & 2 & 2 & 10 & 227300000 & 363680000 & 1 & 76082734 & 3917266\\
20 & 16 & 2 & 2 & 10 & 231987000 & 371179200 & 1 & 75650477 & 4349523\\
21 & 20 & 2 & 2 & 10 & 235400000 & 470800000 & 1 & 96567316 & 3432684\\
22 & 20 & 2 & 2 & 10 & 241022000 & 482044000 & 1 & 94615492 & 5384508\\
23 & 24 & 2 & 2 & 10 & 242875000 & 582900000 & 1 & 119368965 & 631035\\
24 & 24 & 2 & 2 & 10 & 249035000 & 597684000 & 1 & 113576242 & 6423758\\
25 & 24 & 2 & 2 & 10 & 252909000 & 606981600 & 1 & 114007767 & 5992233\\
26 & 24 & 2 & 2 & 10 & 257018000 & 616843200 & 1 & 114640552 & 5359448\\
27 & 24 & 2 & 2 & 10 & 260759000 & 625821600 & 1 & 116283390 & 3716610\\
28 & 24 & 2 & 2 & 10 & 264312700 & 634350480 & 1 & 117757182 & 2242818\\
29 & 30 & 3 & 2 & 10 & 267660000 & 802980000 & 1 & 146924988 & 3075012\\
30 & 32 & 3 & 2 & 10 & 270883000 & 866825600 & 1 & 159159487 & 840513\\
31 & 40 & 4 & 2 & 10 & 274019410 & 1096077640 & 5 & 198926989 & 1073011\\
32 & 60 & 4 & 2 & 10 & 277239300 & 1663435800 & 7 & 299892484 & 107516\\
33 & 64 & 4 & 3 & 10 & 280743910 & 1796761024 & 5 & 319940622 & 59378\\
34 & 70 & 4 & 4 & 10 & 284066930 & 1988468510 & 7 & 349627124 & 372876\\
35 & 90 & 6 & 6 & 10 & 287234900 & 2585114100 & 15 & 449823921 & 176079\\

\bottomrule
\end{tabular}
\caption{All-path checks at unit distance, $U=10^7G$. Here $d_0$ is the
last layer for the first-singleton split, and depth bounds bisections
of the initial interval. The integer threshold is from
\eqref{eq:threshold}. A positive slack means a strict test.}
\label{tab:unit}
\end{table}

\begin{table}[H]\centering\footnotesize
\setlength{\tabcolsep}{3.7pt}
\renewcommand{\arraystretch}{1.11}
\begin{tabular}{@{}rrrrrrrrrrrr@{}}
\toprule
$n$ & $G$ & $J$ & $d_0$ & Depth & $g$ & $H$ & $a_n$ & $UT_n$ & Nodes & Peak & Slack\\
\midrule
36 & 64 & 6 & 4 & 9 & 8 & 3 & 290274480 & 185775667 & 1 & 31836026 & 163974\\
37 & 64 & 8 & 5 & 9 & 8 & 3 & 293192227 & 187643025 & 5 & 31955919 & 44081\\
38 & 80 & 8 & 6 & 10 & 10 & 4 & 295939879 & 236751903 & 1 & 39873374 & 126626\\
39 & 64 & 8 & 6 & 9 & 8 & 7 & 298526627 & 191057041 & 13 & 31990240 & 9760\\
40 & 72 & 10 & 6 & 8 & 9 & 7 & 301542605 & 217110675 & 23 & 35995676 & 4324\\
41 & 80 & 12 & 7 & 9 & 8 & 8 & 304504889 & 243603911 & 15 & 39982764 & 17236\\
42 & 96 & 12 & 8 & 10 & 8 & 10 & 307369255 & 295074484 & 21 & 47999678 & 322\\
43 & 72 & 10 & 9 & 11 & 8 & 7 & 310077917 & 223256100 & 15 & 35984803 & 15197\\
44$^{(0)}$ & 80 & 10 & 9 & 9 & 8 & 8 & 312574400 & 250059520 & 15 & 39910476 & 89524\\
44$^{(1)}$ & 80 & 10 & 9 & 9 & 8 & 8 & 312574400 & 250059520 & 29 & 39992894 & 7106\\
44$^{(2)}$ & 80 & 10 & 9 & 9 & 8 & 8 & 312574400 & 250059520 & 7 & 39927995 & 72005\\

\bottomrule
\end{tabular}
\caption{Variable distances, $U=10^6G$. Superscripts at size 44 index the
three width cases of Section~\ref{sec:44}. The peaks concern layers still
tested by \eqref{eq:target}. Each early singleton branch at size 44
also has to pass the separate strict test \eqref{eq:singlecut}.}
\label{tab:wide}
\end{table}

\clearpage
\section{Supplementary tests for long spans}\label{sec:diagnostics}
The proofs of Theorems~\ref{thm:fixed}--\ref{thm:narrow} are complete
without this appendix, which gives criteria for more restrictive
operations that may help with \eqref{eq:residual}. The example counts
below refer to the rational stacks in the ancillary data.

\subsection{Joining adjacent layers in both directions}\label{sec:join}
Let $\mathcal A$ be a family of closed intervals $[l_i,r_i]$ of positive
length with disjoint interiors. Prescribe masses $f_i\ge0$ and moments
$f_il_i\le z_i\le f_i r_i$. Define
\begin{align*}
 L_{\mathcal A}(t)&=\sum_i(z_i-f_i t)_+,\\
 U_{\mathcal A}(t)&=\sum_i
 \frac{(f_i r_i-z_i)(l_i-t)_+ +(z_i-f_i l_i)(r_i-t)_+}{r_i-l_i}.
\end{align*}
The first function concentrates each mass at its barycenter. The second
splits it between the endpoints. Zero masses require no division.
For a lower layer use $f_i=w_i-1,z_i=w_iq_i-x_i$, and for an upper layer
$\mathcal B$ use $f_j=w_j,z_j=w_jq_j$. An ordered partial-sum approach
to the same contact problem appears in \cite{price}.

\begin{proposition}[Interface criterion]\label{prop:interface}
There is a contact distribution satisfying both layers if and only if
the total masses agree, the total moments agree and
\begin{equation}\label{eq:join}
 L_{\mathcal A}\le U_{\mathcal B},\qquad
 L_{\mathcal B}\le U_{\mathcal A}.
\end{equation}
It suffices to test each inequality at the endpoints of the family on
its right.
\end{proposition}
\begin{proof}
The positive moment of the actual forces lies between $L$ and $U$ for
each family by convexity and the chord bound. The endpoint tests suffice
because the left sides are convex and the right sides are affine between
their endpoints. Far outside the intervals both families give the same
affine function on the left and zero on the right by the total conditions.

For sufficiency, take the union of the two sets of endpoints. At each
such point set $P=\max(L_{\mathcal A},L_{\mathcal B})$. Join consecutive
values linearly and use the common exterior functions. The result is
convex because it interpolates a convex function. It satisfies
$L_{\mathcal C}\le P\le U_{\mathcal C}$ for each family $\mathcal C$,
by convexity below and linear interpolation above. At any endpoint of
$\mathcal C$ the two bounds for that family coincide. Give every knot
of $P$ mass equal to its upward jump in slope. The resulting measure is
nonnegative, with positive moment function $P$.

To split the measure among the intervals of one family, assign interior
atoms to their own intervals. There is no mass in the interior of a gap,
where $L=U$ is affine. For interval $i$, let $A_i$ be the total mass of
the intervals to its right, counting a touching neighbor as to the right.
On its interior the slopes of $P$ lie between $-A_i-f_i$ and $-A_i$.
Indeed $P\ge L$, with equality at both ends, and convexity bounds interior
slopes by the one-sided endpoint slopes. Give interval $i$ the additional
masses
\[
       P'_+(l_i)+A_i+f_i,\qquad -A_i-P'_-(r_i)
\]
at its two ends. They are nonnegative. At a shared endpoint the two
assignments sum to its full slope jump. The total mass is then $f_i$.
The identity
$P(l_i)-P(r_i)=A_i(r_i-l_i)+z_i-f_i l_i$ gives the prescribed moment.
Do the same for the other family. At each atom the totals on the two
sides agree, so pair them by splitting masses as needed. Combining any
repeated pair into one resultant preserves the closed contact interval.
\end{proof}

To apply this to the whole stack, use the \emph{same} $w_i,q_i$ on both
interfaces of a block and require $q_i\le T$ on the bases. The conditions
are exact, with positions still coupled to forces.

\begin{example}
On $[-1,0]$ and $[0,1]$ prescribe loads from above
$(f,z)=(3/4,-1/5),(1/4,1/4)$. Including self-weight, the pressure
centers are $-2/5,3/5$, which fit a single root. A proposed unloaded
upper block centered at $1/20$ matches both totals, and
$L_{\mathcal B}\le L_{\mathcal A}$ by convexity. But the right load must
act at 1 and the upper block ends at $11/20$.
There $L_{\mathcal A}=9/80>0=U_{\mathcal B}$, so both inequalities in
\eqref{eq:join} are needed.
\end{example}

\subsection{Two fixed support intervals}\label{sec:pair}
Keep the upper structure from layer 3 up fixed. We are free to choose
the forces it sends to two specified layer-2 intervals $[b-1,b]$ and
$[a,a+1]$ with $b\le a$. Let the required data of each layer-3 block be
$[l_i,r_i],w_i,z_i=w_i q_i$. Set
\[
                  W=2+\sum_i w_i,\qquad S=a+b+\sum_i z_i.
\]
We ask whether these two supports can in turn rest on a single movable
base on a table ending at $T$.

An upper block meeting only one support must be able to send its entire
force at $q_i$ to it. A block meeting neither is infeasible. For a block
meeting both, the contact intervals are $[c_i,b]$ and $[a,d_i]$, with
$c_i=\max(l_i,b-1)$ and $d_i=\min(r_i,a+1)$. If $f_i$ is its force on
the right, feasibility for that block is equivalent to
\begin{equation}\label{eq:pairinterval}
 0\le f_i\le w_i,\qquad
 (w_i-f_i)c_i+f_i a\le z_i\le(w_i-f_i)b+f_i d_i.
\end{equation}
Its least right-hand moment is
$Z_i(f_i)=\max(af_i,z_i-b(w_i-f_i))$. Both possible upper bounds,
$d_i f_i$ and $z_i-c_i(w_i-f_i)$, are at least this maximum by
\eqref{eq:pairinterval} and the ordering of endpoints.

The right load $u=1+\sum_i f_i$ ranges over a closed interval if the
individual intervals are nonempty. Include prescribed one-sided forces
as constants. The least right moment $Z(u)$ includes the right block's
own moment $a+1/2$. Each variable term $Z_i$ is convex piecewise affine
with slopes first $b$ then $a$. Starting at all lower force bounds, allocate
the increase in total force to segments of slope $b$ before those of
slope $a$. Exchanging equal lengths proves minimality, and the order
respects the precedence of the two segments on each block. Thus $Z(u)$
has at most two affine pieces, also when $a=b$.

The right and left pressures are $Z/u$ and $(S-Z)/(W-u)$, in strictly
decreasing order. A common root requires their difference to be at most
1. The leftmost such root ends at $Z/u$, giving a table edge
$(S+Z/u-1/2)/(W+1)$. Both constraints become easier with smaller $Z$ at
fixed $u$. The necessary and sufficient test is therefore
\begin{equation}\label{eq:twoquadratic}
 u^2+WZ(u)-(S+W)u\le0,\qquad Z(u)\le[(W+1)T-S+1/2]u .
\end{equation}
On each affine piece intersect with the second half-line, then test the
vertex of the first quadratic clipped to the resulting interval. For
rational data the test and a witness can both use rational arithmetic.
The quadratic is related to the rebalancing test of \cite{clip}.

For example, let $b=-1/6,a=1/6$ and use one layer-3 block centered at zero.
Sending half its weight at each of $\pm1/2$ gives terminal pressures
$\pm11/18$, more than one unit apart. Moving the two contacts to
$\pm1/6$ gives terminal pressures $\pm1/2$ and permits a centered root
at table edge zero. This change preserves the higher geometry.

\subsection{A simultaneous bound on all third-layer cuts}\label{sec:env}
Translate so that $m=1$ and $y=0$ in Theorem~\ref{thm:price}. Assume
some $q_i<0$ and put
\[
 E=\sum_i w_i(q_i)_+,\qquad H=W-E,\qquad P=\frac{1/2+E}{W+1}.
\]
As $C\le W+1$, one has $P\le P_*\le T$. Proving
$R-P\le\Root(W+2)$ at every such upper assembly would suffice for the
general question, by $b_*\ge2$ and \eqref{eq:growth}. This is a stronger
comparison than the one required by \eqref{eq:residual}.

Write the rightmost terminal as $[u,u+1]$, with load $w$ and pressure 1.
Let $v$ be the right end of its left neighbor $J$. We have
$0<u<1$ and $v\le u$, with $v$ possibly negative. All terminals farther left end before zero. Put
$\delta=E-w=w_J(q_J)_+$. Then $H\ge1$ since some pressure is negative.

\begin{proposition}[Two-block upper envelope]\label{prop:envelope}
For $\epsilon=0$ or 1 let $h=H+\epsilon$ and suppose $u\ge1/(2h)$.
Set
\[
 d=\max\{1/(2h),\min(v,1-1/(2h))\}.
\]
Use two formal terminal data $([d-1,d],h,0)$ and $([u,u+1],E,1)$,
where the entries denote interval, load and pressure. Let $V(t)$ be the
positive moment of their endpoint loads from above, namely
\[
\begin{array}{c|cccc}
 \text{point}&d-1&d&u&u+1\\ \hline
 \text{force}& hd-1/2&h(1-d)-1/2&Eu-1/2&E(1-u)-1/2 .
\end{array}
\]
For the original layer 2, form $U_{\mathcal A}$ using its required loads
from above as in Section~\ref{sec:join}. Then simultaneously for all $t$,
\[
                       \Phi_3(t)\le U_{\mathcal A}(t)\le V(t).
\]
\end{proposition}
\begin{proof}
The first inequality follows from the contact chord. The two new
intervals are ordered because $d\le u$. Their forces are nonnegative
by construction, by $E\ge w$ and by \eqref{eq:interior}. Put
\[
 g_s(z,t)=(sz-1/2)(z-1-t)_++[s(1-z)-1/2](z-t)_+ .
\]
Then $V=g_h(d,t)+g_E(u,t-1)$ and the old rightmost term is
$g_w(u,t-1)$. The gain on the right is nonnegative, and equals
$\delta(1-t)$ for $t\le u$. This suffices for $t\ge v$.

Suppose $t<v$ and $v<1/(2h)$. If $\delta>0$ then $v>0$ and
$hv\ge(w_J-\delta)v=w_J(v-q_J)+\delta(1-v)\ge1/2$, a contradiction.
So $\delta=0$, and the old upper loads on the left total at most $H-1$
with rightmost possible point $v$. In the new arrangement all the
left upper mass $h-1$ is at $d=1/(2h)>v$, proving the bound.

It remains to take $v\ge1/(2h)$ and $t<v$. First compare the old left
sum with $g_H(v,t)+\delta(1-t)$, temporarily allowing signed coefficients.
For $v-1\le t<v$ only $J$ contributes to the left sum. Its value is
$(v-t)[w_J(q_J-v+1)-1/2]$. The bracket is at most
$H(1-v)-1/2+\delta(2-v)$ because $w_J\le H+\delta$.
Use $(1-t)-(2-v)(v-t)=(1-v)(1-v+t)\ge0$.
For $t<v-1$ the contribution of $J$ is
$w_J(q_J-t)-(v-1/2-t)$ and each farther left term is at most $-tw_i$.
The sum is at most $\delta(1-t)-Ht-(v-1/2-t)$, the desired expression.

Increasing $H$ to $h$ preserves this bound since $0<v<1$. If
$v>1-1/(2h)=d$, the quantity $g_h(v,t)$ is nonpositive for
$v-1\le t<v$. For $t<v-1$ it is
$1/2-v-(h-1)t\le1/2-d-(h-1)t\le g_h(d,t)$. This proves the claim.
\end{proof}

The new terminal data would use a root $[0,1]$ with table edge
$(1/2+E)/(W+1+\epsilon)\le P$. They specify loads, and do not yet
give real blocks above them. In particular the old and new totals
can differ, and \eqref{eq:join} has a second direction.

\parhead{When $u$ is small}
The stronger comparison can be studied even without a priori bounds on
$u$. For a terminal row with arbitrary maximum $m$ write
$P(b)=b+(1/2+\Phi_2(b))/(W+1)$ for $b\ge m-1$. This is increasing since
the Lipschitz constant of $\Phi_2$ is at most $W$. The smallest choice is
$b=m-1$. Short spans already satisfy the comparison by direct replacement.
Among possible violations choose one with the target closest to the
terminal layer.

The target cannot itself be a terminal. Its relative reach is below 2,
whereas $\Root(14)>2$ by Table~\ref{tab:spines}. For $W+2\le13$, put
$K=W+1$. Since $E\ge w$ and $u\le1-1/(2w)$, the terminal bound is
$2-1/(2K)-\sqrt{2/K}$. For $3\le K\le12$ this is below $A_{K+1}$,
as one can check by squaring against the lower endpoints in
Table~\ref{tab:spines}.

Now remove layer 2 and use the old third layer as terminals, adding the
same number of isolated terminal blocks far to the left to preserve $W$.
The new maximum pressure is at most $u+1$, so $b=u$ is allowed.
If $u\le1/[2(H+1)]$, then
\[
 (W+1)u+\Phi_3(u)
 \le (W+1)u+w(1-u)-1/2
 =E+(H+1)u-1/2-\delta(1-u)\le E .
\]
The first inequality is the rightmost block's moment about $u$, with the
other blocks entirely to its left. The new minimum value of $P(b)$ cannot
increase. The target is a layer closer, contrary to the choice. Thus a
minimal-height violation of the stronger comparison would satisfy the
hypothesis of Proposition~\ref{prop:envelope} with $\epsilon=1$.

\subsection{A restricted reconstruction by merging left prefixes}\label{sec:paths}
We now specify a family of transformations and an exact test within that
family. This is related to the path approach of \cite{clip}. Renumber the
old layers above the bases as $j=1,\ldots,H$. Let $W$ be their total
number of blocks, $N=W+B$, and mark a block whose right endpoint $R$ is
to be preserved. Choose an integer $e_0$ with
\[
        H+1\le N'=1+W+e_0\le N,\qquad
        \gamma=\frac12\sum_{a=N'+1}^{N}\frac1a .
\]
A new table edge no farther right than $T+\gamma$ suffices, since
extension to $N$ then restores at least the lost distance.

In layer $j$ take a left prefix of $a_j$ blocks and replace it by a
single helper $[d_j-1,d_j]$. The first prefix is nonempty. Later empty
prefixes are allowed and put an extra helper on the left. Keep the suffix
blocks fixed. A former contact between two retained blocks stays as it
was. A contact from a prefix to a suffix, in either direction, keeps its
force and position and is transferred to the appropriate helper. Delete
all contacts between prefixes, allowing one new force between successive
helpers. This last freedom is essential to the test.

\parhead{Force balances}
For the bottom helper put
$f_0=e_0+\sum_{i\text{ in first prefix}}w_i>0$.
Write $h_j$ for the old total force across the boundary between prefixes
$j,j+1$, with $h_H=0$. Then the helper forces are forced by
\begin{equation}\label{eq:helpers}
           e_j=e_{j-1}+a_j-1,\qquad f_j=h_j+e_j\ge0 .
\end{equation}
Indeed sum the old equations over each prefix. The input from below and
the force sent upwards to the next prefix have changed by $e_{j-1}$ and
$e_j$ respectively. The difference must change from $a_j$ to 1. At the
top $f_H=e_H$ is a nonnegative integer, placed as a vertical column on the
last helper. Counting gives $1+W-\sum_j a_j+H+f_H=N'$. One may terminate
earlier when $e_j=0$ and the next prefix is empty, leaving higher blocks
unchanged. No inter-helper force is then needed at that boundary.

\parhead{Moment balances and projection}
Let $I_j$ and $O_j$ be the fixed transferred moments from below and
from above at the current helper. Let $x=z_{j-1}$ and $z=z_j$ be the
unknown moments corresponding to $f=f_{j-1}$ and $g=f_j$.
Writing $A=I_j-O_j+1/2$, the complete local conditions are
\begin{equation}\label{eq:helperineq}
\begin{gathered}
 d_j=x-z+A,\qquad f(d_j-1)\le x\le fd_j,\qquad
                  g(d_j-1)\le z\le gd_j,\\
 p\le d_j\le p+1\quad\text{for every transferred point }p,\\
 d_j\le\min_{i\text{ retained in layer }j}l_i
           \quad\text{if the suffix is nonempty},\\
 d_j\ge R\quad\text{if the marked block is in the prefix}.
\end{gathered}
\end{equation}
The first equation is moment balance. The next two test contact points,
including zero force, at the current end of each inter-helper edge.
The neighboring layer checks the other end. At the top, if $g>0$ use
a column centered at $z/g$. If $g=0$ the inequalities force $z=0$.
No force between a retained pair changes. Repeated forces between the
same new pair can be combined after checking the transferred points.

For fixed choices in \eqref{eq:helpers} all inequalities are affine
after eliminating $d_j$. An incoming interval of possible $x$ projects
onto an interval of $z$. To do this, write the restrictions as
$a x+b z+c\ge0$. Retain the conditions with $a=0$ and compare every
lower bound for $x$ with every upper bound. This is exact, since any
number between the largest lower and the smallest upper bound works.

The procedure can equally run downwards. If the next layer allows
$z\in[L,U]$, substitute $z=x+A-d_j$ and eliminate $d_j$. In addition
to the transferred-point, suffix and marked-block bounds, use
\[
 \begin{array}{ll}
 x-fd_j+f\ge0,& fd_j-x\ge0,\\
 x-(g+1)d_j+A+g\ge0,& -x+(g+1)d_j-A\ge0,\\
 L\le x+A-d_j,& x+A-d_j\le U .
 \end{array}
\]
At the top omit the last line. This gives an exact interval of $x$,
possibly empty or unbounded. The state consists of the layer, previous
and current prefix lengths, and the current excess before the step.
The next prefix length determines the output data. Take the union over
all choices and discard intervals contained in others at the same
state. Do not fill gaps. A branch with
$e_{j-1}+\sum_{k\ge j}(n_k-1)<0$ can be discarded since even merging
everything leaves a negative final excess, where $n_k$ is the old
occupancy in these renumbered layers. All choices are finite. Projection
and back substitution prove necessity and sufficiency for this rule.

\parhead{Root location}
Write $m$ for the old largest terminal pressure, $Z$ for the sum of
retained terminal moments and $x=z_0$. With a nonempty retained suffix
on the bottom helper layer, $m$ remains its rightmost pressure. The
helper pressure is farther left by \eqref{eq:interior}. In a feasible
placement the leftmost root ends at $m$. Require all retained pressures
in $[m-1,m]$, intersect the input interval with
$[f_0(m-1),f_0m]$, and take the smallest $x$. The table edge is
$(x+Z+m-1/2)/N'$. The same computation also covers the imposed fixed
root $[m-1,m]$ with no retained suffix.

If the first prefix is the entire first layer and the root can move,
the sole pressure is $x/f_0$, with $f_0=N'-1$. The leftmost root ends
there, giving table edge $x/f_0-1/(2N')$. Again minimize $x$.
The marked endpoint has a descending support path to the root.
Its horizontal distance from the root is at most $N'$, so a nonempty
projected interval in this case is bounded below. Subtract
$\gamma$ from the resulting edge in both cases when comparing to the
old table. These formulas optimize the corrected edge subject to
preserving the designated endpoint.

\subsection{Exact examples and scope of the tests}\label{sec:examples}
\parhead{Ten blocks}
Consider eight upper blocks indexed from 0 in order of increasing layer,
then left to right, two per layer. In the following array a triple gives
support index, force and point. A dash in the first component denotes
a terminal resultant.
{\small\[
\begin{array}{c|c|l@{\qquad}c|c|l}
 i&l_i&\text{support data}&i&l_i&\text{support data}\\\hline
 0&0&(-,113/24,78/113)&1&1&(-,79/24,146/79)\\
 2&0&(0,3/2,13/36)&3&1&(0,53/24,1),(1,55/24,2)\\
 4&1/12&(2,1/2,1/12),(3,3/2,13/12)&5&13/12&(3,2,11/6)\\
 6&7/12&(4,1,13/12)&7&19/12&(5,1,25/12)
\end{array}
\]}
The pressure span exceeds one. In \eqref{eq:theta} we have
$y=67/79$, $\theta_0=(78/24)/y$, $\theta_1=79/24$ and $E=79/24$.
Thus \eqref{eq:price} gives the optimum two-base edge $1356884/1031977$.
Use a new root starting at $67/79$,
with $f_0=9$, $z_0=157/16$. A valid sequence has
\[
\begin{array}{c|rrrr}
 j&1&2&3&4\\ \hline
 a_j&2&2&1&1\\
 d_j&55/48&11/6&13/12&19/12\\
 f_j&8&5&4&3\\
 z_j&55/6&25/6&43/12&5/2
\end{array}
\]
and a final column of three centered at $5/6$. Blocks 5 and 7 remain.
The successive support points from the root upwards are
$157/144,55/48,5/6,43/48,5/6$. Each lies in both incident intervals.
The second helper also supplies force 2 at $11/6$ to block 5.
This is the only transferred contact. The four force balances are
$9=1+8$, $8=1+5+2$, $5=1+4$, $4=1+3$. Their moment balances are
\[
\begin{array}{ll}
 157/16=31/48+55/6,&55/6=4/3+25/6+11/3,\\
 25/6=7/12+43/12,&43/12=13/12+5/2 .
\end{array}
\]
The new table edge $(67/79+1/2+157/16)/10=14107/12640$ is farther
left and the marked endpoint is still $31/12$.

\clearpage
\parhead{Two limitations of the rule}
Let $P=y+(1/2+\Phi_2(y))/(W+1)$ be the one-sided comparison edge of
Section~\ref{sec:env} translated back to the original coordinates.
Denote the least corrected edges from Section~\ref{sec:paths} by $C_0$
for a fixed root ending at $m$ and $C_1$ for a movable root.
Table~\ref{tab:adverse} supplies two rational inputs. Each has exactly two
required bases, with the unique top block marked and ending at 1.
For 19 the pressure span even exceeds 2. After placing the first
base with right endpoint $m$, a second base ending at $-307/128$
meets all remaining intervals. The three edge values in each instance are
{\small\[
\begin{array}{c|ccc}
 N&P&C_0&C_1\\ \hline
 14&-6305063/8323328&-181502521/240336096&-98411/128128\\
 19&-4475256365/4947689472&-433891739/489615104&-78779/87552
\end{array}
\]}
For 14 the order is $C_1<P<C_0<P_*$. Moving the root changes
feasibility at $P$. For 19 it is $P<C_1<C_0<P_*$, with
$C_1-P=1330479397/282018299904>0$. Thus even the movable-root version
of this rule cannot always meet the relaxed edge. Both instances can
meet the physical edge $P_*$. The corresponding $A_N$ also exceed
$1-P$, so neither example contradicts the stronger optimal-value
comparison or the main conjecture.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}cll@{}}
\toprule
Layer & 12 upper blocks for $N=14$ & 17 upper blocks for $N=19$\\
\midrule
1 & $(-290),(-162)$ & $(-435),(-307),(-179)$\\
2 & $(-288,0,1),(-151,1)$ & $(-427,0,1),(-299,1,2),(-171,2)$\\
3 & $(-268,0),(-140,1)$ & $(-326,0,1),(-164,2)$\\
4 & $(-243,0),(-115,1)$ & $(-283,0),(-155,1)$\\
5 & $(-221,0,1),(-93,1)$ & $(-271,0),(-143,1)$\\
6 & $(-62,1)$ & $(-132,1)$\\
7 & $(0,0)$ & $(-114,0)$\\
8 & & $(-94,0)$\\
9 & & $(-64,0)$\\
10 & & $(0,0)$\\
\bottomrule
\end{tabular}
\caption{Inputs to the downward projection. Divide the first entry in
each tuple by 128 for the left endpoint $l$. Further entries index
blocks of the preceding layer from 0. With one index transmit the
whole load at its barycenter. With two, send forces $w-(z-wl)$ and
$z-wl$ at $l,l+1$ respectively, for total load $w$ and moment $z$.
Compute from the top down.}
\label{tab:adverse}
\end{table}

\parhead{Computed examples}
The programs \code{base.py} and \code{glue.py} reconstruct 545
interfaces from the rational witness collection. The minimum base counts
are 1, 2 and 3 in 231, 300 and 14 cases respectively. The latter two
groups give 314 long spans. Among 188 two-support tests in
\code{pair.py}, 146 had a long span and one of those could be repaired
with the same fixed supports and edge limit.
The program \code{envelope.py} checks the bound or restart test on the
314 long spans and 990 constructed boundary inputs. The program
\code{path.py} reconstructs a one-root stack for each of the 314 long
spans with the $W+2$ budget at the one-sided comparison edge. It checks
the resulting real blocks and all forces. Finally \code{backward.py}
uses rational projections for Table~\ref{tab:adverse}. Its output lists
the edge values by initial excess. A second program, \code{audit/adverse.py},
projects upwards using open and closed budget bounds. For each of the
four proposed minima it finds a solution at equality and no solution
with a strict improvement. The 19-block calculation is a
counterexample to universal success of the specified transformation
at the one-sided edge, despite all 314 positive examples.

\end{document}